\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,needspace,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\NS}{\operatorname{NS}}

\newcommand{\End}{\operatorname{End}}

\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\Kum}{\operatorname{Kum}}
\newcommand{\OG}{\operatorname{OG}}
\newcommand{\Kthree}{\mathrm{K3}}

\title[O'Grady tenfolds and generalized Kummer powers]{Algebraic Cycles on O'Grady Tenfolds and the Hodge Conjecture for Generalized Kummer Powers}
\author{Dongzhe Zheng}
\date{Revised preprint, December 4, 2026}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={Algebraic Cycles on O'Grady Tenfolds and the Hodge Conjecture for Generalized Kummer Powers},
  pdfauthor={Dongzhe Zheng},
  pdfkeywords={O'Grady tenfolds, OG10, rational Hodge isometries, LLV decomposition, Hartlieb-Shah, generalized Kummer varieties, Hodge conjecture}}

\begin{document}
\raggedbottom
\begin{abstract}
A codimension-three cycle over the deepest stratum of the classical O'Grady tenfold contraction has nonzero projection to the second Looijenga--Lunts--Verbitsky summand. Using the twisted kernels and deformation theorem of the Hartlieb--Shah preprint v1, we show that every rational Beauville--Bogomolov Hodge isometry between projective O'Grady tenfolds is algebraic. The rational Hodge conjecture holds on all self-powers of projective O'Grady sixfolds and tenfolds whose transcendental endomorphism fields contain $\Q(i)$ and $\Q(\sqrt{-3})$, respectively. For projective varieties of generalized Kummer type of dimension at least four, we obtain the rational and generalized Hodge conjectures on all self-powers through the motive generated by the third intermediate Jacobian. In odd Kummer index $n$, our independent proof uses a local intersection on the largest component fixed by inversion on a natural model, complementing the results of Floccari--Fu and Wen--Wen. We also treat self-powers in all four deformation types when a finite-order automorphism acts on the holomorphic symplectic form with order greater than two.
\end{abstract}
\maketitle

\section{Introduction}

Throughout, a projective hyper-K\"ahler manifold means a projective irreducible holomorphic symplectic manifold.

In 1983, Beauville constructed the generalized Kummer variety $K^n(A)$ as the zero fiber of the summation map $A^{[n+1]}\to A$ for an abelian surface $A$ \cite{Beauville}. Xu and Fu--Tian--Vial expressed its motive in terms of $A$ \cite{Xu,FTV}. A projective deformation $X$ of dimension at least four has an intrinsic abelian fourfold, its third intermediate Jacobian $J^3(X)$ \cite{OGradyKummer}. This is a Weil fourfold, meaning that it has a polarization-compatible imaginary quadratic action with multiplicities $(2,2)$ on its holomorphic one-forms. We construct correspondences that recover the full cohomology of $X$ from powers of this fourfold.

\begin{theorem}\label{thm:kummer-intro}
Let $X$ be any projective variety of generalized Kummer type $\Kum^n$, with $n\geq2$. Its rational homological motive is generated by $J^3(X)$ and Tate motives. The rational Hodge conjecture and the generalized Hodge conjecture hold on $X^a$ for every $a\geq1$.
\end{theorem}

For $n=3$, Floccari proved the Hodge conjecture on each variety. Floccari and Fu's hyper-Kummer construction gives motivic generation and the Hodge conjecture on all self-powers in that dimension \cite[Theorem 1.1]{FloccariSix}, \cite[Theorem 13.2(ii) and Corollary 13.4]{FFHyper}. Floccari and Fu proved motivic generation by $J^3(X)$ for even $n$ and, in every dimension, for the summand invariant under the canonical translations \cite[Theorems 1.2 and 2.1]{FFKummer}. Xueqing Wen and Yaoxiong Wen treated the remaining odd case by equivariant localization \cite[Theorem 1.3]{WenWen}. We give an independent argument for odd $n$. In this case the natural model $K^n(A)$ lies in the Hilbert scheme of an even number $n+1$ of points. For each nontrivial character of the translation group $A[n+1]$, we construct a class using the largest component fixed by inversion on $A$ and the exceptional divisors on that component. The local calculation at a fixed cluster of length $d=2m$ gives the intersection number $(-1)^m d$ in Lemma~\ref{lem:punctual}.

The generalized Hodge conjecture on powers of the natural models follows from their motivic decomposition and Vial's result for powers of abelian surfaces \cite{Xu,FTV}, \cite[Section 5.4]{VialGHC}. For arbitrary projective deformations, Markman proved surjectivity of the codimension-two Abel--Jacobi map onto $J^3(X)$, as predicted by the generalized Hodge conjecture in degree three \cite[Theorem 1.10]{MarkmanKummer}. Theorem~\ref{thm:generalized} uses the full homological motive to give geometric support for Hodge substructures in all degrees on every self-power.

For K3 surfaces, the Hodge conjecture on powers reduces to tensors in degree two. For a K3 surface with a CM transcendental endomorphism field, the invariant theory of Ram\'on Mar\'i reduces the conjecture on all self-powers to the square \cite[Theorem 5.4]{RamonMari}. Buskin's theorem on rational Hodge isometries supplies algebraicity on the square, as explained by Varesco \cite{Buskin}, \cite[Theorem 2.2 and Corollary 2.3]{Varesco}. Markman's isometry theorem for varieties of $\Kthree^{[n]}$ type and Floccari and Fu's generation of the homological motive by degree two give the corresponding argument in that deformation type \cite{MarkmanIsom,FFKummer}.

Beauville's Hilbert schemes of points on K3 surfaces give the other infinite series \cite{Beauville}. O'Grady's tenfold (1999) and sixfold (2003) arise as symplectic resolutions of sheaf moduli spaces and give the two other currently known deformation types \cite{OGradyTen,OGradySix}. In both O'Grady types the Looijenga--Lunts--Verbitsky decomposition has summands outside the subalgebra generated by $H^2$ \cite{VerbitskyCohomology,GKLR}. Floccari, Fu and Zhang recover the Chow motives of tenfold resolutions of sheaf moduli spaces on K3 surfaces from the underlying surface \cite[Theorem 1.3]{FFZTen}. This gives the Hodge conjecture on powers of those resolutions when the underlying surface satisfies it on all powers, for instance for a Kummer K3 surface as in Section~\ref{sec:kummer}. For the sixfold models over abelian surfaces, Floccari proved the Hodge conjecture on all self-powers by the analogous motivic description \cite[Corollary 1.2]{FloccariOG6}. Floccari and Fu proved generation by a Weil fourfold of discriminant one and the Hodge conjecture on all self-powers for crepant resolutions of projective locally trivial deformations of the singular sixfold models \cite[Theorem 5.7 and Corollary 5.8]{FFWeil}.

For arbitrary smooth projective members of both deformation types, Floccari, Fu and Zhang showed that the Andr\'e motive is abelian and generated in degree two, and that Hodge classes on all powers are motivated \cite[Corollary 1.17]{FFZTen}. The question here is when algebraic correspondences compare the cohomology of a smooth member with that of a resolution.

Let $X$ be a projective hyper-K\"ahler manifold with Beauville--Bogomolov form $q_X$. Let $T(X)$ be the orthogonal complement of the rational N\'eron--Severi space $\NS(X)_\Q$ in $H^2(X,\Q)$ and put $E_X=\End_{\mathrm{Hdg}}(T(X))$. We call the inclusions $\Q(i)\subset E_X$ and $\Q(\sqrt{-3})\subset E_X$ Gaussian and Eisenstein multiplication, respectively. Both refer only to the rational Hodge structure.

\begin{theorem}\label{thm:main}
The rational Hodge conjecture holds on every self-power of $X$ in each of the following cases.
\begin{enumerate}
\item $X$ has type $\OG6$ and $\Q(i)\subset E_X$.
\item $X$ has type $\OG10$ and $\Q(\sqrt{-3})\subset E_X$.
\end{enumerate}
The generalized Hodge conjecture also holds on every self-power in (1).
\end{theorem}

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:mixed}
The rational Hodge conjecture holds on any finite product whose factors are projective varieties of type $\Kum^n$ with $n\geq2$, projective $\OG6$-resolutions, projective sixfolds of type $\OG6$ with a nonzero rational isotropic divisor, Weil fourfolds, CM abelian varieties, or abelian varieties of dimension at most three. The factors may have independent periods and the Weil fourfolds may have arbitrary discriminants.
\end{theorem}

Here an $\OG6$-resolution means a crepant resolution of a locally trivial deformation of an O'Grady singular sixfold moduli space, as in \cite[Definition 6.1]{FFHyper}.

The lattice discriminants account for the effect of the two quadratic fields on the rational N\'eron--Severi form. For the sixfold, Gaussian multiplication makes that form isotropic and gives a Lagrangian fibration on a birational model. For two projective Lagrangian fibrations over the same smooth projective base related by a connected Tate--Shafarevich twist, we construct inverse algebraic correspondences on graded rational cohomology. The construction works on all strict supports, including those in the discriminant. It takes a sixfold with an isotropic divisor to a twist birational to an $\OG6$-resolution.

For the tenfold, Eisenstein multiplication makes the N\'eron--Severi space represent $-6$ over $\Q$. Ancona, Cavicchi, Laterveer and Sacc\`a proved the Lefschetz standard conjecture for the Laza--Sacc\`a--Voisin tenfolds \cite[Theorem 1.2]{ACLS}. Hartlieb and Shah proved it for all projective tenfolds of type $\OG10$ and constructed cyclic isometries on the primitive cohomology of cubic fourfolds using twisted Fourier--Mukai kernels \cite[Theorem 6.1 and Corollary 6.5]{HS}. Using these kernels, we prove algebraicity of every rational Beauville--Bogomolov Hodge isometry between projective tenfolds of type $\OG10$. The algebraic comparison brings a period with a rational class of square $-6$ to a locally trivial deformation of the O'Grady contraction. The inverse image of the deepest singular stratum gives a codimension-three class $\beta$ on the resolution. If $\beta$ lay in the subalgebra generated by $H^2$, the polarized Fujiki formula and the self-intersection of $\beta$ would force a rational proportionality factor $\lambda$ of quadratic forms to satisfy $\lambda^2=648/29$. The $29$-adic valuation is odd. The class therefore has nonzero projection to the second irreducible Looijenga--Lunts--Verbitsky summand \cite[Theorem 1.2(iv)]{GKLR}, which supplies the additional algebraic class needed for generation of the homological motive by degree two.

Xu proved the rational Hodge conjecture for products of natural generalized Kummer varieties \cite{Xu}. The mixed-product theorem includes all their projective deformation periods and the other factors in Theorem~\ref{thm:mixed}. Its proof uses Markman's algebraicity theorem for Weil classes in arbitrary discriminant and the CM theorem of van Hoften and Sempliner \cite{MarkmanWeil,vanHoftenSempliner}. It separates the derived Hodge groups of the abelian factors and recovers the remaining tensors from the CM factors.

We call the eigenvalue of a finite-order automorphism of $X$ on $H^{2,0}(X)$ its multiplier. A multiplier of order greater than two gives a CM endomorphism field in degree two. For varieties of $\Kthree^{[n]}$ type this suffices by the degree-two results above. For the O'Grady types the prime-order lattice classifications and the separate argument for powers of two give the divisor classes needed for the algebraic comparisons.

\begin{corollary}\label{cor:automorphism}
Let $X$ be of one of the four known types of projective irreducible holomorphic symplectic manifolds. Suppose a finite-order automorphism of $X$ acts on $H^{2,0}(X)$ by a root of unity of order greater than two. Then the rational Hodge conjecture holds on every self-power of $X$.
\end{corollary}

\begin{corollary}\label{cor:og10-cm-picard}
Let $X$ be a projective tenfold of type $\OG10$ with Picard rank at least four and with $E_X$ a CM field. The rational Hodge conjecture holds on every self-power of $X$.
\end{corollary}

\section{Degree two and CM multiplication}\label{sec:cm}

The rational Hodge conjecture asserts that every rational cohomology class of type $(p,p)$ on a smooth complex projective variety is the class of an algebraic cycle with rational coefficients. A rational Hodge substructure $V\subset H^k(X,\Q)$ has Hodge coniveau at least $c$ if all Hodge bidegrees of $V(c)$ have nonnegative coordinates. The generalized Hodge conjecture asserts that such a substructure is supported on a closed algebraic subset of codimension at least $c$ \cite{GrothendieckConiveau}.

We use rational Betti cohomology and homological motives with rational coefficients. We call a map algebraic if it is induced by a rational algebraic correspondence, with the indicated Tate twist. A graded algebraic isomorphism of total cohomology transfers the Hodge conjecture on all self-powers by taking exterior products of the isomorphism and its algebraic inverse. The same argument applies to a direct summand of a finite sum of Tate twists of tensor powers of a variety satisfying the conjecture on all its self-powers. In lattice notation, $U$ is the integral hyperbolic plane and $U(k)$ is the plane with its pairing multiplied by $k$.

By Zarhin's theorem, $E_X=\End_{\mathrm{Hdg}}(T(X))$ is either totally real or CM \cite{Zarhin}. The simple Hodge structure $T(X)$ is faithful on its $(2,0)$ line, since evaluation gives a unital field embedding $E_X\hookrightarrow\C$. Let $g$ be a finite-order automorphism of $X$ whose multiplier has order $m$. Its restriction to $T(X)$ has minimal polynomial equal to the $m$th cyclotomic polynomial. Hence $\Q(\zeta_m)\subset E_X$ and $\varphi(m)$ divides $\dim_\Q T(X)$, where $\zeta_m$ is a primitive $m$th root of unity. If $m>2$, then $E_X$ is CM and $\dim_\Q T(X)$ is even.

If $K=\Q(\sqrt{-d})$ is contained in $E_X$, with $d>0$, the restriction of $q_X$ to $T(X)$ is the trace of a $K$-Hermitian form. Indeed the adjoint involution on $E_X$ is complex conjugation by Zarhin, and the trace pairing on $K$ turns the Beauville--Bogomolov pairing into a $K$-Hermitian pairing. Diagonalize it over $K$. A Hermitian coefficient $c\in\Q^{\times}$ gives the rational pair $\langle2c,2dc\rangle$. Thus, for $r=\dim_K T(X)$, the determinant of $T(X)$ has rational square class $d^r$.

\begin{lemma}\label{lem:cm}
Assume that $E_X$ is CM and that $h^2(X)$ and its Beauville--Bogomolov duality are algebraic. Assume also that all rational Hodge isometries of $H^2(X,\Q)$ are algebraic. Then every Hodge tensor in $h^2(X)$ and its Tate twists is algebraic. If $h^2(X)$ and Tate motives generate the full homological motive, the Hodge conjecture holds on $X^a$ for every $a\geq1$.
\end{lemma}

\begin{proof}
The rational N\'eron--Severi summand is cut out algebraically by divisors and their $q_X$-dual basis. Let $E=E_X$ and let $\alpha\in E$ be a primitive element. For a rational parameter $t$ outside a finite set, $u=(1+t\alpha)/(1+t\overline\alpha)$ is primitive and satisfies $u\overline u=1$. For distinct embeddings the rational functions of $t$ are distinct. Their coefficients in degrees one and two recover the images of $\alpha-\overline\alpha$ and $\overline\alpha$, since $\alpha-\overline\alpha\ne0$ in every embedding. Thus one can avoid all coincidences and poles at once. The involution adjoint to $q_X$ restricts to complex conjugation on $E$, so multiplication by $u$ on $T(X)$ extends, by the identity on $\NS(X)_\Q$, to a rational Hodge isometry. Its powers realize all of $E$ algebraically.

Zarhin identifies the Hodge group of $T(X)(1)$ with the restriction of scalars of the full unitary group over the maximal totally real subfield $E^+$. After extending coefficients to a splitting field, the invariant tensors are generated by contractions between the standard and dual factors, as in the degree-two argument for K3 surfaces \cite[Theorem 2.2]{Varesco}. The embedding projectors come from $E$, and the pairings come from $q_X$. Taking a coefficient trace gives rational algebraic tensors. The final assertion follows by the algebraic summand property of tensor generation.
\end{proof}

The algebraic duality hypothesis holds whenever the Lefschetz standard conjecture holds for $X$. If $\dim X=2n$ and $h$ is ample, the polarized Fujiki identity gives a nonzero multiple of $q_X$ off the line $\Q h$ from $\int_X xyh^{2n-2}$. On the line $\Q h$ it differs by a nonzero rank-one correction. Its orthogonal projector is algebraic, since it sends $x$ to $h\int_X xh^{2n-1}/\int_X h^{2n}$. Correcting the two scalars gives the Beauville--Bogomolov duality map and its algebraic inverse. The Lefschetz standard conjecture also gives the algebraic K\"unneth projectors.

For varieties of $\Kthree^{[n]}$ type, the Lefschetz standard conjecture is due to Charles and Markman \cite{CharlesMarkman}. Markman proves algebraicity of the rational degree-two isometries \cite[Theorem 1.1]{MarkmanIsom}, and Floccari and Fu give generation of the homological motive by $h^2$ \cite[Theorem 4.2]{FFKummer}. Lemma~\ref{lem:cm} proves the Hodge conjecture on all self-powers in this deformation type whenever $E_X$ is CM, giving the $\Kthree^{[n]}$ case of Corollary~\ref{cor:automorphism}. In dimension two the same argument uses Buskin's theorem and the K\"unneth decomposition of a K3 surface \cite{Buskin}.

\section{Connected twists and O'Grady sixfolds}\label{sec:og6}

A connected Tate--Shafarevich twist of a Lagrangian fibration is obtained by gluing local isomorphic fibrations with transition automorphisms that are locally exponentials of holomorphic vertical vector fields. Such a transition belongs to the identity component of the automorphism group of each fiber, so it acts trivially on ordinary fiber cohomology.

\begin{proposition}\label{prop:twists}
Let $X\to B$ and $Y\to B$ be projective Lagrangian fibrations from smooth projective holomorphic symplectic manifolds to a smooth projective base. Suppose they are related by a connected Tate--Shafarevich twist. Their graded rational cohomologies are isomorphic by an algebraic correspondence with algebraic inverse.
\end{proposition}

\begin{proof}
Write $n=\dim B$ and $P_j(X)={}^{p}H^j(Rf_*\Q_X[2n])$, with analogous notation for $Y$. Let $Z$ be a strict support, which means that the corresponding summand of $P_j(X)$ is the intermediate extension from a dense smooth open in $Z$ of a local system shifted by $\dim Z$. The analytically local isomorphisms and the connected transition maps identify the generic strict-support stalks for the two fibrations. In fact the transitions induce the identity on the cohomology of every fiber, hence on the successive perverse grades of its stalk. The resulting identification is an isomorphism of Hodge structures by GAGA on the projective fibers.

Put $r=\dim Z$. The Hamiltonian group scheme acts algebraically, with affine point stabilizers \cite[Theorem 13 and Remark 38]{DKS}. Let $A_b$ be the maximal abelian variety quotient of its identity component at a general point $b\in Z$. The support theorem of de Cataldo--Kim--Schnell gives $\dim A_b=r$. It identifies the strict-support stalk $M_j=H^{-r}(P_{j,Z}(X)_b)$ with a weight-$2n-r+j$ Hodge substructure in ordinary fiber degree $2n-r+j$, using Deligne's splitting. The stalk vanishes for $|j|>r$. The ordinary action of the group on fiber cohomology induces contractions by $H_1(A_b,\Q)$ on the strict-support grades, and the string of stalks is free under these contractions \cite[Theorems 66 and 98, Proposition 82, Lemmas 83--84 and Remark 92]{DKS}. In particular the action map from $\bigwedge^{r-j}H_1(A_b,\Q)\otimes M_r$ to $M_j$ is an isomorphism. Indeed the free comodule over $H^*(A_b,\Q)$ is concentrated in grades $-r,\ldots,r$, so its top grade generates it under exterior contraction. These inputs also apply to $Y$.

Choose a dense smooth connected open $U\subset Z$ where the restricted families are flat. There is a finite \'etale cover of a smaller such open over which the given identification on stalks is induced by an algebraic isomorphism of the restricted schemes. The relative scheme $\Isom_U(X_U,Y_U)$ is represented by the open graph locus of the relative Hilbert scheme. The local analytic isomorphisms have a common graph Hilbert polynomial, since that polynomial is locally constant and the transitions lie in connected automorphism groups. The corresponding part of the isomorphism scheme is of finite type. After shrinking the base its connected components in the fibers are parametrized by a finite \'etale cover. Indeed one first splits the finitely many connected components of the geometric generic fiber over a finite Galois extension, spreads their open and closed decompositions to an \'etale cover, and shrinks to ensure geometric connectedness of their fibers. The analytic isomorphisms select one sheet and the connected-transition condition makes that selection independent of the patch. This section is algebraic by comparison of finite \'etale covers with finite topological covers. A closed point of the chosen generic component spreads to a finite \'etale multisection on a smaller open. Denote the corresponding isomorphism by $s:X_{\widetilde U}\simeq Y_{\widetilde U}$. On every sheet its effect on fiber cohomology is the desired one, since it differs from the analytic comparison by an automorphism in the same connected component.

Pass to a further finite \'etale cover to separate the irreducible components of the reduced generic fiber. Take functorial projective resolutions of their reduced closures over $\widetilde U$. The smooth identity-component group scheme preserves these closures. Functoriality for smooth maps lifts its action to the resolutions, since the action map is a projection composed with an automorphism over the group. After shrinking, the resolutions are smooth projective families $u_i:D_i\to X_{\widetilde U}$, birational to their reduced fiber components. After a further finite \'etale cover choose sections as base points for the Albanese morphisms $v_i:D_i\to A_i$, and let $a_i$ be the relative dimension of the abelian scheme $A_i$. Compare both fibrations with the same $D_i$ and $A_i$, using $u_i$ for $X$ and $s\circ u_i$ for $Y$.

At a general point over $b$, the kernel of the Hamiltonian action on a component resolution is affine, as it is contained in a point stabilizer. The Nishi--Matsumura theorem, applied to the faithful quotient action, shows that the induced map from $A_b$ to the Albanese variety of the resolution has finite kernel \cite[Theorem 2]{Brion}. The Albanese morphism is equivariant for the resulting translation action. The maps
\[
 \Phi_j=\bigoplus_i(v_i)_*(u_i)^*:\ M_j\longrightarrow
 \bigoplus_i H^{2a_i-r+j}((A_i)_b,\Q)
\]
are jointly injective. For $j=r$, pullback to the component resolutions identifies top component cohomology, and the integral of the Albanese pushforward of a top-degree class equals its integral on the resolution. In other grades, equivariance gives commutation with contraction for pullback. For Albanese pushforward, the square formed by the two action maps over the group and by the proper equivariant morphism is Cartesian, since action by each group element is invertible. Proper pushforward therefore also commutes with the action on cohomology and its contractions. On the abelian target, contraction of a volume form is injective on each exterior power of the image of $H_1(A_b,\Q)$. Consequently $\Phi_j$ is the composite of the tensor product of the top-grade injection with $\bigwedge^{r-j}H_1(A_b,\Q)$ and these componentwise contractions. This proves the assertion.

Take smooth projective compactifications of the $A_i$ and $D_i$ over the closures of their supports. Resolve the maps from the $D_i$ to the $A_i$, $X$ and $Y$ over $B$, preserving the given schemes over $\widetilde U$. Pullback is induced on derived direct images by the adjunction unit. For a proper morphism $v:D\to A$ of smooth total spaces of dimensions $d_D,d_A$, pushforward is induced by the dual trace $Rv_*\Q_D[2d_D](d_D)\to\Q_A[2d_A](d_A)$. Apply these constructions over $B$. Over $U$ the map $v_i$ is between smooth families over the finite cover, so trace restricts to fiber pushforward. Restriction of pullback to a fiber follows from proper base change also for the singular fibers of $X$ and $Y$. These maps include all sheets over $b$. On perverse cohomology of the shifted direct images, source grade $j$ maps into target grade $j+a_i-r$. Indeed the ordinary shift is $2(a_i-n)$ and the target total dimension is $a_i+r$. On the generic strict-support stalk in ordinary degree $2a_i-r+j$, the abelian families have only this perverse grade. Thus lower-perverse lifts of a class in $M_j$ make zero contribution, and the map on the strict-support grade is the injection just computed. The images for $X$ and $Y$ agree because $s$ agrees on ordinary cohomology with the local analytic identification and both maps use the same resolutions and Albanese morphisms.

For $j\geq0$, the polarization on each abelian family gives an inverse Lefschetz operator with primitive polarization signs
\[
 L_{i,j}:H^{2a_i-r+j}((A_i)_b)\longrightarrow H^{r-j}((A_i)_b).
\]
The exponential of the first Chern class of the relative Poincar\'e line bundle induces degree reversal between the cohomologies of $A_i$ and its dual. Indeed its powers give exterior duality for the perfect pairing of their first cohomologies. Composing a polarization isogeny and using the transpose and an inverse polynomial gives a reversing correspondence and its algebraic inverse on $A_i$. Conjugating ample cup powers by this correspondence supplies a map inverse to hard Lefschetz up to an invertible endomorphism, which can again be inverted by a polynomial. The primitive projectors used to insert the signs are successive Lefschetz splittings. For example, in degree $p\leq a_i$ the projector onto the image of cupping by an ample class $L$ is $L(L^{a_i-p+2})^{-1}L^{a_i-p+1}$, where the inverse is taken from degree $2a_i-p+2$ to $p-2$, and the image in degrees $p<2$ is zero. These cycles spread over a dense open and extend by closure over $B$. Include the Tate twist $(a_i-n)$ on each target of $\Phi_j$ when choosing the polarization signs. The form induced by the direct sum of the $L_{i,j}$ and the Poincar\'e pairings, over all sheets, then restricts nondegenerately to the common image of $\Phi_j$.

Compose the map for $Y$, the direct sum of the $L_{i,j}$, and the transpose map for $X$. The transpose is the Verdier dual map and pairs the indicated generic grade with $M_{-j}(X)$. The nondegenerate restriction gives an isomorphism from $M_j(Y)$ to $M_{-j}(X)$ with the twist. Composing with the $j$-th power of a relatively ample class of $X$ gives an isomorphism $M_j(Y)\simeq M_j(X)$ by relative hard Lefschetz. The shifts in half cohomological degrees are $a_i-n$, $r-j-a_i$, $n-r$ and $j$, so the resulting correspondence $C_{Z,j}$ has degree zero. For grade $-j$ in the direction from $Y$ to $X$, take the transpose of the construction with $X$ and $Y$ exchanged.

An algebraic cycle supported on a fiber product over $B$ induces a map of derived direct images by resolving its components and taking the pullbacks and traces above. For the abelian correspondences these resolutions can be taken smooth over a smaller open, so their action there is the prescribed fiberwise action. Perverse truncation is functorial for the resulting maps with their indicated shifts. On each strict-support stalk the determinant of a linear combination of the finitely many $C_{Z,j}$ is a polynomial in its coefficients. It is nonzero because the corresponding term is invertible on that stalk. Choose a common rational coefficient tuple outside the finitely many zero loci. Intermediate extension and semisimplicity show that the resulting map is invertible on every perverse cohomology sheaf and hence on total cohomology. The ordinary algebraic correspondence $C$ has an algebraic inverse, given by a rational inverse polynomial in ${}^t C C$ followed by ${}^t C$.
\end{proof}

\begin{proposition}\label{prop:OG6iso}
The homological motive of every projective sixfold of type $\OG6$ with a nonzero rational isotropic divisor is generated by a Weil fourfold of discriminant one. In particular the Hodge conjecture holds on all its self-powers.
\end{proposition}

\begin{proof}
The lattice is $U^3\perp\langle-2,-2\rangle$, with discriminant group of exponent two. A primitive vector of divisibility two has even coordinates in the hyperbolic planes and an odd coordinate on at least one negative factor, so its square is $-2$ or $-4$ modulo eight. Hence a primitive isotropic vector has divisibility one. The results of Mongardi and Rapagnetta give a birational model with a Lagrangian fibration over $\PP^3$ \cite[Theorem 7.2 and Corollary 7.3]{MR}. Mark the primitive fibration class $e$ as one generator of a hyperbolic plane and let $f_0$ be the other. Let $a$ generate one negative square-two factor. The class $\delta=a+2f_0$ has square $-2$, divisibility two, and $(\delta,e)=2$.

For the holomorphic form $\sigma$ on the chosen model, the connected Tate--Shafarevich family has marked periods $[\sigma+t e]$. This is the degenerate twistor period formula \cite[Section 2.2.2 and Theorem 2.2.10]{Abasheva}. By Abasheva's K\"ahler theorem the twist is an irreducible hyper-K\"ahler manifold \cite[Theorem A]{Abasheva}. With $t=-(\delta,\sigma)/(\delta,e)$ the twist has the divisor $\delta$, and $\delta+Ne$ is a positive rational Hodge class for large positive $N$. The twist is therefore projective \cite[Lemma 3.2.1 and Theorem 3.2.3]{Abasheva}.

The period argument applies to any projective sixfold of type $\OG6$ with a primitive class of square $-2$ and divisibility two. Let $X_0\to M_0$ be the original symplectic resolution of an Albanese fiber of a moduli space on an abelian surface. Its exceptional half-divisor $a$ has these invariants, and pullback identifies $H^2(M_0,\Q)$ with $a^\perp$ \cite[Section 6]{MR}, \cite[Section 6.1]{FFHyper}. The primitive vectors of square $-2$ and divisibility two form a single orbit of $\mathrm O^+(U^3\perp\langle-2,-2\rangle)$. Swapping the negative generators interchanges their two discriminant classes, and within each class the claim follows from the Eichler criterion for a lattice containing two hyperbolic planes. The orientation-preserving group is the monodromy group \cite[Lemma 2.6 and Theorem 5.5]{MR}. Thus the given class can be marked as $a$ in the same component as the original resolution.

The marked period in $a^\perp$ is realized by the locally trivial Torelli theorem for singular symplectic varieties with a crepant resolution \cite[Theorem 1.3]{BLTorelli}. The perpendicular projection of a rational positive class is still positive, so the contracted space is projective \cite[Theorem 1.2]{BakkerLehn}. Blowing up its reduced singular locus gives a simultaneous resolution of type $\OG6$ in the same marked component \cite[Theorem 1.1]{BLTorelli}, \cite[Definition 6.1]{FFHyper}. The global Torelli theorem for smooth manifolds gives a birational equivalence with the sixfold with which we started the period argument \cite{Verbitsky}. The homological motive of an $\OG6$-resolution is generated by a Weil fourfold of discriminant one \cite[Theorem 5.7]{FFWeil}, whose powers satisfy the Hodge conjecture \cite[Theorem 1.2]{FFWeil}. For the twist with class $\delta$, Proposition~\ref{prop:twists} and the algebraic correspondence for birational projective hyper-K\"ahler manifolds \cite{Riess} transfer the motivic assertion to $X$, including the degree projectors from the resolution.
\end{proof}

\begin{proposition}\label{prop:gaussian}
Every projective sixfold of type $\OG6$ with Gaussian multiplication has a nonzero rational isotropic divisor.
\end{proposition}

\begin{proof}
The determinant square class of the Beauville--Bogomolov lattice $U^3\perp\langle-2,-2\rangle$ is $-1$. The Gaussian trace form on $T(X)$ has square determinant. The N\'eron--Severi space consequently has determinant class $-1$, and its rank is even. In rank two it is hyperbolic, and in rank at least six it is isotropic by Meyer's theorem.

In rank four, let $v$ be a finite place at which $-1$ is a square. The ambient form splits over $\Q_v$, including its last binary summand. The Gaussian trace form on $T(X)$ is a sum of pairs $\langle c,c\rangle$, which also split over $\Q_v$. Witt cancellation then shows that the N\'eron--Severi space splits over $\Q_v$. At any other finite place its determinant is nonsquare, whereas every anisotropic quaternary form is a scalar multiple of a quaternion division-algebra norm and has square determinant. It is therefore isotropic at those places as well. The space is indefinite over $\mathbb R$, so Hasse--Minkowski gives rational isotropy.
\end{proof}

Propositions~\ref{prop:OG6iso} and~\ref{prop:gaussian} give the Hodge conjecture in Theorem~\ref{thm:main}(1).

\begin{lemma}\label{lem:OG6arith}
For a projective sixfold of type $\OG6$ carrying a finite-order automorphism of multiplier order greater than two, either $\NS(X)_\Q$ is isotropic or $\NS(X)$ contains a primitive class of square $-2$ and ambient divisibility two.
\end{lemma}

\begin{proof}
The order of the action on $H^2(X,\Z)$ equals the multiplier order. Indeed every finite-order symplectic automorphism acts trivially on $H^2$ by Grossi--Onorati--Veniani \cite[Theorem 1.1]{GOV}, and the reverse divisibility follows from the action on $H^{2,0}$. If an odd prime $p$ divides the order, take the power whose action on $H^2$ has order $p$. Its invariant lattice is contained in $\NS(X)$, since invariant vectors pair to zero with $H^{2,0}$ and $H^{0,2}$. The corrected table of Grossi--Muller \cite[Table 5]{GMCorrect} shows that all odd-prime invariant lattices contain a rational hyperbolic plane except $\langle6,-2\rangle$ and $\langle14,-2\rangle$. In these two cases a generator $v$ of the negative summand has pairings divisible by two with the invariant lattice. The sum of the invariant and coinvariant lattices contains $pH^2(X,\Z)$ by the orbit-sum operator. As $p$ is odd it follows that $(v,H^2(X,\Z))\subseteq2\Z$, and $q(v)=-2$ gives equality of divisibility. It remains primitive since the invariant lattice is primitive.

Otherwise the multiplier order is a power of two at least four, so $T(X)$ carries $\Q(i)$ and Proposition~\ref{prop:gaussian} gives rational isotropy.
\end{proof}

In the exceptional square-minus-two case the same period argument gives an $\OG6$-resolution birational to the given sixfold. Proposition~\ref{prop:OG6iso} covers the isotropic case. This proves Corollary~\ref{cor:automorphism} for sixfolds.

\section{O'Grady tenfolds}\label{sec:og10}

\subsection{Rational isometries and algebraic transport}

\begin{proposition}\label{prop:OG10isom}
Every rational Beauville--Bogomolov Hodge isometry between projective tenfolds of type $\OG10$ is algebraic. The graded homological motives of any two such tenfolds are isomorphic if their second rational cohomologies are Hodge isometric.
\end{proposition}

\begin{proof}
Use the marked lattice $\Lambda=U^3\perp E_8(-1)^2\perp A_2(-1)$, and let $\mathrm O^+(\Lambda)$ preserve the orientation of maximal positive subspaces. For each integer $k$ larger than the bound in \cite[Proposition 5.3]{HS}, Hartlieb and Shah construct transverse fibrations on a tenfold with N\'eron--Severi lattice $U(k)$ and a twisted hyperholomorphic bundle on the product of the two untwisted Lagrangian models \cite[Construction 5.1 and Theorem 5.8]{HS}. For each $k$, call the two marked models the initial pair. In the common marking, the two fibration classes are $\omega_1=\gamma_1$ and $\omega_2=k\mu_1+\gamma_2$. The isotropic partners of these classes are $\theta_1=\mu_1$ and $\theta_2=\mu_2$ in the markings of the respective untwisted models. Put $W=\langle\omega_1,\omega_2\rangle^\perp_\Q$. Each map $i_\nu:W\to(\omega_\nu^\perp/\omega_\nu)_\Q$ is a rational isometry. The quotient coordinates of the source and target are respectively
\[
 e=\gamma_2,\quad f=\mu_2,
 \qquad e'=\gamma_1-k\mu_2,\quad f'=\mu_1.
\]
The period can be chosen so that the only rational Hodge endomorphisms of each primitive quotient are scalars. Indeed the period domain for $W$ projects isomorphically onto each primitive period domain, and the eigenlines of any nonscalar rational endomorphism lie in a finite union of proper linear subspaces. The period quadric spans its ambient projective space. We avoid the resulting countably many proper analytic loci in the very general choice in Construction 5.1. Thus each individual Poincar\'e isometry acts on the primitive cohomology of its untwisted model by a sign $\epsilon_\nu$. It preserves this subspace because it preserves the four-dimensional space spanned by $\omega_\nu,\theta_\nu$ and the two additional Mukai vectors $u_0,v_0$ \cite[Proposition 4.1]{HS}.

On $H^2$ each $B$-field multiplication adds only a multiple of $v_0$. On the four-dimensional subspace above the Poincar\'e maps take $v_0$ to $\omega_\nu$, $\omega_\nu$ to $-v_0$, and $\theta_\nu$ to $u_0-3\omega_\nu$. These are the formulas for half-dimension five. The normalized composite factors as the two Poincar\'e maps and the two parallel transports, with the $B$-field multiplications at the endpoints \cite[Proposition 2.10 and Lemma 5.6]{HS}. For a source primitive vector $x$, its image after the first Poincar\'e map and transport is $v\in\omega_1^\perp$, lifting $\epsilon_1 x$. The coefficient of $u_0$ after the second Poincar\'e map is the coefficient of $\theta_2$ in $v$, and the last $B$-field multiplication preserves that coefficient. On the extended Mukai lattice, degree reversal preserves the $H^2$ summand \cite[Lemma 2.16]{HS}. Thus this coefficient vanishes and $v=i_1^{-1}(\epsilon_1 x)$ lies in $W$. The $H^2$ component at the target is $\epsilon_2i_2(v)$. Now $i_1$ takes $\gamma_2,\gamma_1-k\mu_2$ to $e,-kf$, and $i_2$ takes them to $-kf',e'$. Hence relative to the alignment $e\mapsto e', f\mapsto f'$, the primitive map is $\epsilon_1\epsilon_2\,r_{e+kf}$, as in the cyclic isometry calculation of \cite[Corollary 6.5]{HS}. On the Lagrangian hyperbolic plane the map is minus the identity relative to the alignment, since both Poincar\'e maps take $v_0$ to the respective fibration class \cite[Lemma 5.6]{HS}.

The integral alignment on the two hyperbolic planes in the common marking is
\[
 (\gamma_1,\mu_1,\gamma_2,\mu_2)
 \longmapsto (k\mu_1+\gamma_2,\mu_2,\gamma_1-k\mu_2,\mu_1).
\]
It reverses positive orientation, as is seen by varying $k$ to zero over the reals, where it exchanges the two positive directions of these planes. The degree-two map $\psi$ of the normalized kernel reverses the positive cone on $(1,1)$, since it takes the two nef fibration vectors to one another with opposite signs. Thus $-\psi$ is the parameter giving compatible K\"ahler cones in \cite[Theorem 5.8]{HS}. The negative of the inverse alignment preserves orientation. Postcomposing $-\psi$ with it gives the block map $-1$ on the Lagrangian plane and $\epsilon_1\epsilon_2\,r_{e+kf}$ on the orthogonal complement. The integral map that is the identity on the plane and minus the identity on its complement also preserves positive orientation, since the complement has positive index two. Use it if $\epsilon_1\epsilon_2=1$ to obtain the signed reflection $-r_{e+kf}$ on $\Lambda_\Q$. The initial markings are parallel transports through the middle fibration \cite[Section 6.2]{HS}. Onorati's monodromy theorem keeps both in the same component after these integral changes \cite[Theorem 5.4]{Onorati}.

For a signed reflection and any marked projective source, apply surjectivity of the first projection in Markman's paired period space to the component of the realigned initial pair \cite[Lemma 5.7 in the published version, Lemma 5.14 in arXiv v2]{MarkmanIsom}. A point of this component over the chosen source has target period given by the assigned isometry. The target is projective because the isometry carries a rational positive $(1,1)$ class to one. The twisted bundle deforms to this pair by \cite[Theorems 2.17 and 5.8]{HS}. A prescribed target in the same marked component over the same period can then be reached by the specialization-of-graphs cycle of \cite[Theorem 5.2]{MarkmanIsom}. Its action is parallel transport and gives the prescribed degree-two marking comparison.

For a twisted vector bundle $\mathcal E$ of rank $s$, the ordinary bundle $\mathcal E^{\otimes s}\otimes\det(\mathcal E)^{-1}$ has Chern character $\kappa(\mathcal E)^s$, where $\kappa$ is the normalized Chern character. The root with constant term $s$ is unique in the graded cohomology ring by the finite binomial expansion. This proves that $\kappa$ is flat under the deformation and is algebraic at the projective endpoints by GAGA for the ordinary bundle. The product with the square root of the Todd class remains flat and algebraic. By \cite[Lemma 2.16]{HS} the transform for the initial pair is invertible and degree reversing. These properties persist for the flat class. For the initial pair, cupping by $c_2^4$ and then applying the component from $H^{18}$ to $H^2$ gives the degree-two map up to a nonzero rational scalar \cite[Lemma 3.7]{MarkmanIsom}. This extraction commutes with parallel transport, so the same scalar works for the deformed comparison. Integral orientation-preserving isometries have an invertible graded comparison from the specialization-of-graphs cycle and monodromy. Thus both kinds of generators have the required degree-two correspondence and an invertible comparison on total cohomology.

To generate the full rational group, choose a standard split plane $\langle e,f\rangle$ of $\Lambda$, with orthogonal complement $L_0$. Products of the signed reflections for two large integers give all rational positive diagonal scalings by the identities
\[
 (-r_{e+kf})(-r_{e+\ell f})=D_{\ell/k},\qquad
 D_s(e)=se,\qquad D_s(f)=s^{-1}f.
\]
For integral $x\in L_0$ the Eichler transformation
\[
 T_{e,x}(a e+b f+w)=\bigl(a-(w,x)-b(x,x)/2\bigr)e+b f+w+bx
\]
is integral and orientation preserving. Conjugating it by $D_s$ scales the parameter $x$ by $s$, so every rational parameter is available. Every nonisotropic line is carried into the split plane. If $b=0$ but $a\ne0$, the integral negative reflection $r_{e-f}$ exchanges $e$ and $f$. If both vanish, first apply $T_{e,w}$ to make the $e$-coordinate nonzero. With $b\ne0$, use $T_{e,-w/b}$ to remove $w$. For a line $\Q(e+cf)$ now obtained, if $c>0$ a diagonal scaling replaces $c$ by $m^2c$ for an integer $m$ making this an arbitrarily large integer. If $c<0$, the matrix formula gives $r_{e+cf}=D_{-1/c}r_{e-f}$. Thus every negative reflection and every signed positive reflection belongs to the generated group. Cartan--Dieudonn\'e expresses an orientation-preserving rational isometry as a product with an even number of positive reflections. Changing each of those to its signed version preserves the product.

Decompose an orientation-preserving isometry in these generators and realize each carried period. The intermediate tenfolds are projective by the rational positive $(1,1)$ criterion. The degree-two correspondences compose to give the assigned isometry. To handle the other orientation, apply this construction to its negative and negate the resulting degree-two cycle.

For the graded comparison, one reversing transform $\Psi$ from any projective source to a projective target also supplies the Lefschetz inverses, recovering \cite[Theorem 6.1]{HS}. The transpose and an inverse polynomial in ${}^t\Psi\Psi$ give an algebraic inverse to $\Psi$. Write $d=10$ for the dimension and choose ample classes on both sides, with cup operators $L_X,L_Y$. For $i\leq d$, the component of degree $2i-2d$ of $\Psi^{-1}L_Y^{d-i}\Psi$ gives an algebraic isomorphism $K_i:H^{2d-i}(X)\to H^i(X)$. Compose $K_i$ with the inverse polynomial of $K_i L_X^{d-i}$ on $H^i(X)$ to obtain $(L_X^{d-i})^{-1}$. This is the Lefschetz standard conjecture and gives algebraic K\"unneth projectors. It follows that each reversing transform becomes a graded isomorphism after composition with the degreewise Lefschetz identifications and their inverses. Compose these graded comparisons along the same sequence of periods to obtain the asserted isomorphism of graded homological motives.
\end{proof}

\Needspace{6\baselineskip}
\subsection{The deepest stratum of the O'Grady contraction}

\begin{proposition}\label{prop:OG10wall}
If the rational N\'eron--Severi space of a projective tenfold of type $\OG10$ represents $-6$, its full homological motive is generated by $h^2$ and Tate motives.
\end{proposition}

\begin{proof}
Let $X_0\to M_0$ be the O'Grady symplectic resolution of the moduli space with Mukai vector $2v_0$, where $v_0$ is primitive and $v_0^2=2$. Its exceptional divisor has primitive class $\eta$ of square $-6$ and divisibility three, and $H^2(M_0,\Q)$ pulls back to $\eta^\perp$. The singular locus is $\operatorname{Sym}^2Y_0$, where $Y_0$ is the smooth primitive moduli space of $\Kthree^{[2]}$ type. The diagonal is its deepest stratum. Its inverse image $D_0$ is a smooth $\operatorname{LG}(2,4)$-bundle over $Y_0$. The transverse resolution is modeled on the cotangent bundle of $\operatorname{LG}(2,4)$. Along a fiber the exceptional divisor is cut by the determinant of the rank-two symmetric form. Thus $\eta|_G=-2H$ on a fiber $G$, where $H$ is its Pl\"ucker generator. These are the local models in \cite{LehnSorger}, \cite[Section 1]{GGO}, and \cite[Section 2, Theorem 2.4 and Section 3.2]{BertiniGiovenzana}.

By the locally trivial period theorem of Bakker and Lehn, the marked periods of the contracted spaces fill the period domain in $\eta^\perp$ \cite[Theorems 1.1 and 1.3]{BLTorelli}. A rational Hodge class of positive square in $H^2(M,\Q)$ gives projectivity of $M$ \cite[Theorem 1.2]{BakkerLehn}. Its simultaneous resolution is given by blowing up the reduced singular locus. The deepest stratum $Y$, its inverse image $D$, and the local model above persist under locally trivial deformation. Thus $Y$ is a smooth projective fourfold of $\Kthree^{[2]}$ type. For an arbitrary projective $X$ with a rational class of square $-6$, a rational Witt isometry of the full lattice moves that class to $\eta$. The transported period lies in $\eta^\perp$. The orthogonal projection of an ample class to this perpendicular is still a rational positive $(1,1)$ class. This gives a projective contraction at the new period. Proposition~\ref{prop:OG10isom} supplies the graded motivic comparison with $X$.

On the resolution of this contraction, put $V=H^2(X,\Q)$ and $q_0=q_X(\eta)=-6$. Let $Q^\vee\in\operatorname{Sym}^2 V$ be the inverse form, $\beta=[D]\in H^6(X,\Q)$, and $p:D\to Y$ the ruling. For $y\in\eta^\perp$, the restriction to $D$ is $p^*y_Y$ since $y$ comes from the contracted space. The quadratic form $q_Y(y_Y)$ is nonzero as a polynomial in $y$, by taking the pullback of an ample class on the contracted space. If $\beta$ lay in $\operatorname{Sym}^3V$, the Fujiki formula of $X$ would give $\int_X \beta x^7=q_X(x)^2$ times a cubic polynomial in $x$. The map from $\operatorname{Sym}^3 V$ to these cubics is injective, by the nondegenerate pairing with the Verbitsky space in degree fourteen, spanned by the powers $x^7$. Write $x=y+t\eta$. The integral is divisible by $t^3$ because $\dim Y=4$. The cubic is consequently a multiple of $t^3$, since $q_X(x)$ is prime to $t$.

Here $b_2=24$ and the Fujiki constant $945$ is $9!!$, so the polarized intersection is the sum over all pairings of ten inputs \cite{Rapagnetta}. For
\[
 P=\eta^3-\frac{3q_0}{b_2+8}\eta Q^\vee
\]
this gives $\int_X Px^7=630(\eta,x)^3q_X(x)^2$. Indeed the two coefficients for $\eta^3x^7$ are $630$ and $315$ on $(\eta,x)^3q_X(x)^2$ and $q_0(\eta,x)q_X(x)^3$, respectively. The coefficient for $\eta Q^\vee x^7$ is $105(b_2+8)$ on $(\eta,x)q_X(x)^3$. The coefficient of $t^3$ for $\beta$ is $35(-16)3q_Y(y_Y)^2$, since $\int_G \eta^3=-16$ and the Fujiki constant of $Y$ is three. Under the assumption $\beta\in\operatorname{Sym}^3V$, comparison forces $q_Y(y_Y)=\lambda q_X(y)$ for a nonzero rational $\lambda$, by unique factorization of the squared forms. It then gives $\beta=\lambda^2P/81$.

On each fiber $G$ the restriction of the ambient symplectic form to $T_G\wedge T_G$ vanishes because $H^0(G,\Omega_G^2)=0$. The contraction pairing of $T_G$ with $T_D|_G/T_G=T_{p(G)}Y\otimes\mathcal O_G$ also vanishes, by $H^0(G,\Omega_G^1)=0$. The vertical tangent is therefore the symplectic perpendicular of $T_D$, by dimension. It follows that $N_{D/X}|_G\simeq\Omega_G$. The self-intersection formula and $\chi(G)=4$ give
\[
 \int_X \beta^2y^4=-4\int_Y y_Y^4=-12\lambda^2q_X(y)^2.
\]
The pairing sums for $\eta^6y^4$, $\eta^4Q^\vee y^4$, and $\eta^2(Q^\vee)^2y^4$ are respectively
\[
 45q_0^3q_X(y)^2,\qquad
 9(b_2+8)q_0^2q_X(y)^2,\qquad
 3(b_2+6)(b_2+8)q_0q_X(y)^2,
\]
using $(\eta,y)=0$. These constants also follow by contracting the polarized power of $q_X$ against each inserted inverse form. Substitution gives
\[
 \int_X P^2y^4=\frac{261}{16}q_0^3q_X(y)^2.
\]
Thus $\beta=\lambda^2P/81$ would give the value $-29\lambda^4q_X(y)^2/54$. Comparison with the self-intersection forces $\lambda^2=648/29$. This is impossible for rational $\lambda$, since the $29$-adic valuation is odd. The projection of $\beta$ outside the Verbitsky component is nonzero.

The Lefschetz standard conjecture gives algebraic degree projectors and polarizations on all powers. The Hodge--Riemann bilinear relations imply that numerical equivalence equals homological equivalence in this tensor category, so the category is semisimple. In its Tannakian group consider the kernel of the action on $h^2$ and Tate motives. Its elements preserve the cup product and the degree grading. They therefore commute with the Looijenga--Lunts--Verbitsky action. In fact they fix every raising operator by a degree-two element, and the compatible lowering operator is uniquely determined by the raising operator and grading for a Lefschetz element. These triples generate the Lie algebra. Green, Kim, Laza and Robles show that the representation consists of two absolutely irreducible summands of multiplicity one, the Verbitsky summand and the summand of highest weight $(2,2)$ \cite[Theorem 1.2(iv)]{GKLR}. The kernel fixes the former since it is generated by the unit under the Lie algebra and acts by a scalar on the latter. It fixes the algebraic class $\beta$, which projects nontrivially to that summand, so the scalar is one. Tannakian duality now shows that $h^2$ and Tate motives generate the full homological motive.
\end{proof}

\subsection{CM endomorphism fields and finite automorphisms}

Suppose first that the tenfold has Eisenstein multiplication. Its Picard rank is even, since $b_2=24$ and $\dim_\Q T(X)$ is even. In rank two the lattice determinant class is $-3$ and the Eisenstein trace form on $T(X)$ has determinant $3^{11}$ modulo squares, which has class $3$. Thus the N\'eron--Severi determinant class is $-1$, and the plane is hyperbolic. In particular it represents $-6$.

For Picard rank at least four, adjoining $\langle6\rangle$ to the rational N\'eron--Severi form gives an indefinite space of rank at least five, so it is isotropic by Meyer's theorem. If an isotropic vector has nonzero last coordinate, rescaling that coordinate to one gives a vector of square $-6$ in the N\'eron--Severi space. Otherwise the N\'eron--Severi space contains a nonzero isotropic vector and, by nondegeneracy, a hyperbolic plane. The latter also represents $-6$. Thus Propositions~\ref{prop:OG10isom} and~\ref{prop:OG10wall}, together with Lemma~\ref{lem:cm}, prove Corollary~\ref{cor:og10-cm-picard}. Together with the rank-two Eisenstein case, they also prove Theorem~\ref{thm:main}(2).

For the automorphism corollary, the Picard rank is again even when the multiplier order $m$ exceeds two. Only rank two remains.

Every finite-order symplectic automorphism of a tenfold of type $\OG10$ is the identity \cite{GGOV}. The order of the automorphism equals its multiplier order. For an odd prime divisor of $m$, pass to the corresponding prime-order power. Its invariant lattice lies in the N\'eron--Severi lattice. In Billi and Grossi's odd-prime classification the invariant rank is at least four except for the order-three rows with $U,U(3)$ and the order-twenty-three row with Gram matrix $\left(\begin{smallmatrix}-6&-3\\-3&10\end{smallmatrix}\right)$ \cite[Table 9, rows 48--50 and 70]{BG}. A rational hyperbolic plane represents $-6$, as does the last displayed lattice. If $m$ is a power of two, the condition $\varphi(m)\mid22$ leaves only $m=4$ in rank two. The automorphism preserves an ample orbit sum on the N\'eron--Severi lattice and acts by a sign on its negative perpendicular, so its square fixes the lattice pointwise. On $T(X)$ its square acts by minus one. Thus the invariant lattice of its square is exactly the N\'eron--Severi lattice. The rank-two involution rows give $\langle2,-6\rangle$, $U$, $U(2)$, and $\langle2,-2\rangle$ \cite[Table 6, row 1, and Table 7, rows 79--80]{BG}. They all represent $-6$ over $\Q$.

Propositions~\ref{prop:OG10isom} and~\ref{prop:OG10wall}, followed by Lemma~\ref{lem:cm}, give Corollary~\ref{cor:automorphism} for $\OG10$.

\subsection{Periods without nonsymplectic automorphisms}

Both field conditions in Theorem~\ref{thm:main} occur in positive-dimensional period families whose very general members have no nonsymplectic automorphisms. Let $p\geq5$ be prime and let $(e_i,f_i)$ be the standard bases of the three hyperbolic planes of the relevant Beauville--Bogomolov lattice. Take the primitive sublattice $N=\langle e_1,pf_1+e_2\rangle\simeq U(p)$. Its orthogonal complement in the first two hyperbolic planes is spanned by $e_1-pf_2$ and $e_2$, pairing to $-p$. Thus $N^\perp_\Q$ contains two rational hyperbolic planes. Write their bases as $(e,f),(e',f')$.

For $\OG6$ choose $J$ acting by $(e,f,e',f')\mapsto(e',f',-e,-f)$ and by the quarter turn on $\langle-2,-2\rangle$. This is a rational isometry satisfying $J^2=-1$. For $\OG10$ let $J$ on $\langle e,e'\rangle$ have matrix $R=\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$, and on $\langle f,f'\rangle$ let it be $R^{-t}$. Each of the remaining negative summands $E_8(-1)$ and $A_2(-1)$ splits over $\Q$ into planes $\langle-a,-3a\rangle$. For $A_2(-1)$ use the sum and difference of simple roots. For $E_8(-1)$ use its usual rational coordinate form $\langle-1\rangle^8$ and in each four-coordinate block use the orthogonal vectors
\[
 u_1,\qquad u_2+u_3+u_4,\qquad u_2-u_3,\qquad u_2+u_3-2u_4.
\]
The squares in this order are $-1,-3,-2,-6$. On each negative binary plane choose multiplication by a primitive cube root of unity in its Eisenstein norm form. Thus in the tenfold lattice $J$ is orthogonal and satisfies $J^2+J+1=0$.

In each case consider the positive period lines in one complex eigenspace of $J$. The period set is nonempty and positive dimensional, since $N^\perp$ has positive index two and $J$ is a fixed-point-free orthogonal rotation. Period surjectivity and the positive divisor in $N$ give projective manifolds \cite{Verbitsky}. Their very general N\'eron--Severi lattice is $N$, since a nonzero rational vector in $N^\perp$ pairs nontrivially with some period line. Their very general transcendental endomorphism field is $\Q[J]$. Indeed a rational operator preserving every line in the period set is scalar on the chosen eigenspace and, by conjugation, on the other eigenspace. These operators form the field $\Q[J]$. Each other rational endomorphism therefore cuts out a proper locus of periods.

An automorphism of such a member acts on $T(X)$ by an element of $\Q[J]$ integral over $\Z$ and of norm one, hence by a root of unity. An integral isometry of $N=U(p)$ preserving the positive cone is the identity or the exchange of its primitive isotropic generators. On the $p$-primary discriminant group of $N$ these have eigenvalues among $1,-1$. Because the ambient lattice is unimodular at $p$, the discriminant groups of $N$ and its orthogonal complement are identified by gluing. An action on $T(X)$ by a primitive root of order $3,4,$ or $6$ would satisfy the corresponding cyclotomic polynomial on the discriminant group. None of those polynomials has $1$ or $-1$ as a root modulo $p$. The action $-1$ on $T(X)$ is also impossible, since neither of the two allowed actions on the discriminant of $N$ is $-1$. Thus all automorphisms act trivially on $T(X)$. The same gluing rules out the exchange on $N$, so every automorphism acts trivially on $H^2$ and fixes a polarization. The polarized automorphism group is finite. In the tenfold case symplectic rigidity therefore gives a trivial automorphism group \cite{GGOV}.

\section{Generalized Kummer varieties}\label{sec:kummer}

\begin{theorem}\label{thm:kummer}
For every $n\geq 2$ and every projective variety $X$ of generalized Kummer type $\Kum^n$, the homological motive of $X$ is generated by its third intermediate Jacobian $J^3(X)$. In particular the rational Hodge conjecture holds on every self-power of $X$.
\end{theorem}

Write $2n=\dim X$ and $N=n+1$. The Hodge conjecture also holds on every self-power of a Kummer K3 surface. If $A$ is an abelian surface, $A\times A$ is a Weil fourfold of discriminant one for the action of $i$ given by $(a,b)\mapsto(-b,a)$. In a rational basis of $H^1(A)$, its Hermitian form has matrix $i$ times the alternating polarization matrix up to sign, so its determinant is a rational square. The two eigenvalues on $H^{1,0}(A\times A)$ each have multiplicity two. Apply \cite[Theorem 1.2]{FFWeil} and take the factor $A$. The Kummer surface is dominated with degree two by the blowup of $A$ at its two-torsion points. Pullback and half the pushforward split its motive as a summand of the motive of that blowup, which adds only Tate classes.

Denote the canonical translation group by $\Gamma_N\simeq(\Z/N)^4$. On a natural model $K^{N-1}(A)$ it is $A[N]$. Floccari and Fu prove that the $\Gamma_N$-invariant homological motive is generated by $J^3(X)$, a Weil fourfold of discriminant one, for every $n\geq2$. They prove the result for the full motive when $N$ is odd \cite[Theorems 2.1 and 1.2]{FFKummer}. We will use the invariant motive for even $N$ and give the argument for the nontrivial characters.

\subsection{The translation characters}

\begin{lemma}\label{lem:characters}
Let $\chi$ be a nontrivial character of $\Gamma_N$ of order $d$, and put $r=N/d$. The lowest and highest nonzero degrees of $H^*(X,\C)_\chi$ are $2(N-r)$ and $2(N+r-2)$. In each of these degrees the character space is a line of Tate type. The lowest line generates $H^*(X,\C)_\chi$ under cup product with $H^*(X,\C)^{\Gamma_N}$.

On the natural model let $B^d_\theta$ be the closure of the inverse image of the Hilbert--Chow stratum of cycles $\sum_{i=1}^r d x_i$ with distinct $x_i$ and $\sum_i x_i=\theta\in A[d]$. With the pushforward convention for the action on cycles, the lowest line is spanned by
\[
 B^d_\chi=\sum_{\theta\in A[d]}\psi(-\theta)[B^d_\theta],
 \qquad \chi=\psi\circ[r].
\]
\end{lemma}

\begin{proof}
Use the finite étale map $A\times K^{N-1}(A)\to A^{[N]}$ sending $(a,\xi)$ to $t_a\xi$. It is the pullback of $[N]\colon A\to A$ along the summation map $s\colon A^{[N]}\to A$. Let $\mathcal L$ be the local system of order $d$ corresponding to the character on the cover, choosing the deck convention that identifies its cohomology with the $\chi$-part. Translation acts trivially on the cohomology of the first factor. Consequently
\[
 H^*(A^{[N]},s^*\mathcal L)
   \simeq H^*(A,\C)\otimes H^*(K^{N-1}(A),\C)_\chi.
\]
Restricting to $\{0\}\times K^{N-1}(A)$ in this identification means augmenting the first factor to $H^0(A,\C)$. The restriction is surjective both for this character and for the invariant ring.

On an ordered cycle, the pullback of $\mathcal L$ under addition is the exterior tensor product of its pullbacks to the factors, by the addition law on $\pi_1(A)$. Thus a multiplicity-$j$ part in the twisted Hilbert-scheme description carries coefficients $\mathcal L^{\otimes j}$. The Fock-space description and multiplication rule of Nieper-Wi{\ss}kirchen \cite[Theorems 1.2 and 1.4]{NieperTwisted} apply here, since the canonical class of $A$ is trivial. For $d\nmid j$, the cohomology with coefficients in $\mathcal L^{\otimes j}$ vanishes, as follows by taking a nontrivial summand of the cohomology of the multiplication-by-$d$ cover. Choose a trivialization of $\mathcal L^{\otimes d}$ and its powers. The remaining summands are represented by products of creation operators with lengths $d\mu_1,\dots,d\mu_\ell$, labels $\alpha_i\in H^*(A,\C)$ and $\sum\mu_i=r$. Their degrees are
\[
 2(N-\ell)+\sum_i\deg\alpha_i.
\]
The minimum is attained only for the partition into $r$ parts of size $d$, all labeled by the unit. The creation correspondence for this partition is supported on the closure of the stratum with $r$ distinct support points of multiplicity $d$. On restriction to the summation fiber it gives the fundamental classes of the components $B^d_\theta$, with the coefficients in the character line. Translation by $a\in A[N]$ sends $\theta$ to $\theta+ra$. This action is transitive, and the Fourier sum is the coefficient vector for $\chi$.

To verify cyclicity, filter the twisted space by the number of parts of size $d$ labeled by the unit. Work by descending induction on that number, starting from the lowest class. Consider a monomial with $i$ such parts and a further part of size $ds$ labeled by $\gamma$. Replace the latter part by $s$ parts of size $d$ labeled by the unit. By induction the resulting element lies in the module generated by the lowest class. Multiply it by the untwisted class represented by an $s$-cycle labeled by $\gamma$ and $N-s$ singleton cycles labeled by the unit. In the multiplication rule, a term in which the $s$-cycle misses all but $s-1$ of the distinguished $i+s$ unit parts leaves at least $i+1$ of them untouched. The terms that meet $s$ distinct distinguished parts join them to one $ds$-cycle. For this orbit the graph defect is zero. The two permutations and their product have respectively $ds-s+1$, $s$, and $1$ cycles on $ds$ letters, and their sum is $ds+2$. The label of the joined part is $\gamma$. The joining terms all have the same coefficient up to the common normalization, since the joined labels are units and the trivialization of $\mathcal L^{\otimes d}$ is multiplicative. Their sum is a nonzero multiple of the desired monomial modulo terms with at least $i+1$ unit parts. This proves the induction and hence cyclicity on the Hilbert scheme. Surjectivity of restriction gives cyclicity on the summation fiber.

The lowest line is of Tate type by its fundamental class. Poincaré duality pairs $\chi$ with $\chi^{-1}$ and gives the highest degree and its Tate type. The canonical translation group is transported under deformation. The character spaces and cup products are parallel, and the Hodge type of a one-dimensional eigenspace of the fixed weight is locally constant. This proves the assertions on every marked deformation. The argument for cyclicity is due to Floccari and Fu \cite[Section 7]{FFKummer}.
\end{proof}

\subsection{Lefschetz correspondences}

For every $n\geq2$, the Fourier--Mukai equivalence needed for Foster's criterion comes from two natural projective Kummer models \cite[Section 4]{DWZ}. The equivariant bundle of Donovan, Wang and Zhang's Proposition~4.2 is locally free, and the projections from the isospectral schemes to the smooth models are finite flat. Pullback of the bundle and pushforward along the product of these maps preserve local freeness. The invariants form a direct summand by averaging, and the line factor in their formula~(4) preserves local freeness. The resulting kernel is untwisted.

Their stability argument first uses an integral big and nef polarization $L$ \cite[Lemma 5.3]{DWZ}. To pass to an ample class, fix an integral ample $L'$ on the product and write $R$ for the rank of the kernel $E$. For a saturated subsheaf $F$ of rank $0<s<R$, global generation of $E^\vee(kL')$ for one fixed $k$ gives an effective divisor of class $ksL'-c_1(F)$ by taking the exterior power of the resulting inclusion. The coefficients of positive degree in the slope difference with respect to $L+\epsilon L'$ are therefore bounded above uniformly in $F$, by nefness of $L,L'$. The constant coefficient is a strictly negative rational number at most $-1/(R(R-1))$, because $L$ is integral. One sufficiently small positive rational $\epsilon$ makes every difference negative. This is the ample perturbation in \cite[Lemma 5.4]{DWZ}. The class $L'$ can be taken as a sum of pullbacks of ample classes on the two factors. The equivalence therefore satisfies Foster's criterion \cite[Theorem 9.2]{Foster}. The extra parity hypothesis there for even $n$ is odd $b_2$, and here $b_2=7$. The criterion gives the Lefschetz standard conjecture at every projective period of this deformation type.

\subsection{Inversion and a punctual intersection}

Assume $N$ is even. On the natural model let $Z$ be the fixed component of inversion consisting generically of $N/2$ distinct free pairs. It is the unique fixed component of dimension $N$, with Hilbert--Chow image $\operatorname{Sym}^{N/2}(A/\{\pm1\})$ \cite{KMO}. For $b\in A[2]$ denote by $D_b\subset Z$ the exceptional divisor above configurations with one orbit at $b$. Its generic fiber is the $\PP^1$ of centered length-two subschemes at $b$. The restricted Hilbert--Chow morphism is a symplectic resolution. Its semismallness implies that above strata of codimension at least four in the image there are no additional exceptional divisors. The translations $A[2]\subset\Gamma_N$ preserve $Z$ and permute these divisors.

The canonical automorphisms, including inversion, and their smooth fixed loci deform with $X$ \cite[Section 2]{FFKummer}. The corresponding largest component has $h^{2,0}=1$, as on the natural model, where it is birational to a Hilbert scheme on the Kummer K3 surface \cite{KMO}. The induced $A[2]$-action on $H^{2,0}(Z)$ is trivial because this line is generated by the restriction of the symplectic form of $X$. For every nontrivial character $\nu$ of $A[2]$, the transported class
\[
 D_\nu=\sum_{b\in A[2]}\nu(b)[D_b]
\]
therefore remains of type $(1,1)$ on $Z$. It is rational and is algebraic on every projective fiber by the Lefschetz $(1,1)$ theorem. The classes $[Z]$ and $i_*D_\nu$, for $i:Z\hookrightarrow X$, are thus available on every projective deformation. In dimension six, related divisor classes on fixed components were used by Floccari \cite[Section 6.1 and Proposition 6.5]{FloccariSix}.

\begin{lemma}\label{lem:punctual}
Let $d=2m$ and $W$ be the free-pair component of the inversion-fixed locus of $(\C^2)^{[d]}$. Let $P_d$ be the locus of length-$d$ schemes supported at one point, and $D$ the exceptional divisor of $W$ over configurations containing the singular point of $\C^2/\{\pm1\}$. For the inclusion $i_W\colon W\hookrightarrow(\C^2)^{[d]}$, the local degree is
\[
 \int_W i_W^*[P_d]\,[D]=(-1)^m d.
\]
\end{lemma}

\begin{proof}
The two eigenbundles of the tautological bundle on $W$ have rank $m$. Put $\delta=c_1(V^+)-c_1(V^-)$. The open with no support at the origin is the Hilbert scheme of $m$ points on $(\C^2\setminus\{0\})/\{\pm 1\}$. It includes configurations with collisions. On this open the determinant ratio is the norm, pulled back by Hilbert--Chow, of the sign line of the double cover. To see this locally, trivialize the sign line in disjoint neighborhoods of the support points. A change of the trivialization by $-1$ contributes its power given by the length of that cluster. The sign line has order two, so $\delta$ vanishes rationally on the open. Semismallness excludes further divisors above strata with a singular support in codimension at least four, and hence $\delta=c[D]$. Along the generic exceptional $\PP^1$, the invariant summand at the length-two cluster consists of constants and the odd summand is the dual of the tautological tangent line. Their degrees are zero and one. Since $D$ has degree $-2$ and all other pairs give constant bundles on this curve, $\delta=[D]/2$.

Use the antidiagonal torus with parameter $t$. Every fixed finite subscheme is supported at the origin. Every homogeneous polynomial for the antidiagonal action is a monomial times a polynomial in $xy$ with nonzero constant term. This latter factor is invertible modulo a sufficiently high power of the maximal ideal. It follows that a fixed ideal is monomial. Its tautological weights on the boxes of the partition are $(j-i)t$. By the equivariant small-diagonal formula of Chaput and Evain \cite[Theorem 5.1]{ChaputEvain}, the restriction of $[P_d]$ is $(-1)^{d-1}d$ times the restriction of $c_{d-1}(\mathcal O^{[d]})$. Thus only hooks contribute, since every other partition has at least two zero weights.

Write a hook as $(d-k,1^k)$ and put $a=d-k-1$. Every hook lies in $W$. After swapping axes if necessary, write $a=2p$ and $k=2q-1$. Choose $p$ pairs on the first axis with monic equations $f_s(x)\to x^{2p}$ and $q$ pairs on the second axis with monic equations $g_s(y)\to y^{2q}$, both even in their argument, with $g_s(0)/f_s(0)\to0$. The ideals of the union contain $xy$, $xf_s(x)$, and $g_s(y)+(g_s(0)/f_s(0))(f_s(x)-f_s(0))$. Their limits generate the hook ideal $(xy,x^{a+1},y^{k+1})$, of the same colength. This argument includes $p=0$ with $f_s=1$.

At the hook indexed by $k$, the three restrictions are
\[
 \begin{aligned}
 [P_d]|_k&=(-1)^{d-1+k}d\,t^{d-1}a!k!,\\
 \delta|_k&=-m(-1)^k t,\\
 e_T(TW)|_k&=(-1)^m t^d\prod_{h\text{ even}}h^2.
 \end{aligned}
\]
The middle formula is the alternating sum of the tautological weights on the two arms. For the last formula, inversion is the torus element $-1$ and the invariant tangent weights are the pairs $\pm ht$ for even hook lengths $h$. Their unsigned product over one of each pair is $d\,2^{m-1}\lfloor a/2\rfloor!\lfloor k/2\rfloor!$, by listing the lengths $d,1,\ldots,a,1,\ldots,k$. The product under integration has compact support, since all centered punctual subschemes are supported at the origin. Localization gives
\[
 \int_W i_W^*[P_d]\,\delta=(-1)^m dm
 \sum_{k=0}^{d-1}\frac{a!k!}{(d\,2^{m-1}\lfloor a/2\rfloor!\lfloor k/2\rfloor!)^2}=(-1)^m m.
\]
For the last equality, the even and odd $k$ contributions agree after interchanging $a$ and $k$. For $k=2u$ put $v=m-1-u$. After extracting $d^2 4^{m-1}$, the numerator is twice the convolution of $\binom{2u}{u}$ with $(2v+1)\binom{2v}{v}$. Its generating function before the factor two is $(1-4z)^{-1/2}(1-4z)^{-3/2}$, whose coefficient in degree $m-1$ is $m4^{m-1}$. The sum is $1/d$. Now use $[D]=2\delta$.
\end{proof}

\subsection{The highest translation-character class}

Fix $\chi$ and $d,r$ as above. Let $L$ be the Hilbert--Chow pullback of an ample class on the symmetric power, averaged over the translations if necessary. We construct $C$ and an even nonnegative integer $s$ such that
\begin{equation}\label{eq:kummerL}
 \int_X C B^d_{\chi^{-1}}L^s\ne0.
\end{equation}
If $r$ is even, take $C=[Z]$ and $s=r$. The intersections above the top-dimensional image consist generically of $r/2$ distinct free pairs of support points, each support having multiplicity $d$. Their sum is zero, so only $\theta=0$ contributes. Each pair contributes the punctual self-intersection $(-1)^{d-1}d$ of Ellingsrud and Str{\o}mme \cite{EllingsrudStromme}. The image at this dimension is irreducible and has positive degree against $L^r$. Boundaries have smaller image dimension, so their contributions push forward to zero in dimension $r$.

If $r$ is odd, $d$ is even and $\nu=\chi|_{A[2]}$ is nontrivial. Indeed $[r]$ is identity on $A[2]$, and triviality of a character of $A[d]$ there would force its order to divide $d/2$. Take $C=i_*D_\nu$ and $s=r-1$. Above the image in dimension $r-1$ the intersection for $D_b$ consists generically of $b$ with multiplicity $d$ and $(r-1)/2$ distinct free pairs, each again of multiplicity $d$. This occurs only when $\theta=b$. The local degree of the cluster at $b$ is $(-1)^{d/2}d$ by Lemma~\ref{lem:punctual}, and the remaining local factors are the nonzero punctual self-intersections. These coefficients and the degree against $L^{r-1}$ are independent of $b$ by translation. The Fourier weight at $b$ is $\nu(b)^{-1}$ and cancels the weight of $D_b$ in $D_\nu$. The sixteen equal contributions sum to a nonzero number. Any boundary stratum has smaller image dimension.

For both parity cases the generic local product calculation can be made in $A^{[N]}$. Before restriction to the summation fiber, consider the stratum with distinct support points of multiplicity $d$, without a sum condition. Summation is smooth on the Hilbert scheme and restricts to the weighted addition map in support coordinates, so the pullback has multiplicity one along the $B_\theta^d$ in question. Since $C$ is already supported in the fiber, the projection formula gives the same refined intersection there. In disjoint analytic neighborhoods of the supports the Hilbert scheme and the punctual loci factor. A free pair gives a diagonal between two isomorphic factors exchanged by inversion. A fixed support gives the centered pair component $W$ and divisor $D$ of Lemma~\ref{lem:punctual}. Hence the pushforward of the refined intersection to the support stratum has the product of the stated local degrees. Strata with smaller image dimension contribute zero to the pushforward in dimension $s$. This verifies~\eqref{eq:kummerL}.

Throughout the marked local deformation the parallel classes $C$ and $B^d_{\chi^{-1}}$ are Hodge classes. The generalized Fujiki identity \cite{Fujiki} therefore gives
\[
 \int_X C B^d_{\chi^{-1}}x^s=c\,q_X(x)^{s/2}\qquad (x\in H^2(X,\Q)),
\]
with $c\ne0$ by~\eqref{eq:kummerL}. For an invariant ample class $h$ at any projective period, $q_X(h)>0$. Hence $\pi_\chi(Ch^s)$ spans the highest line, where $\pi_\chi$ is the character projector in the group ring of $\Gamma_N$. This class is algebraic because the projector, $C$ and $h$ are algebraic at that period. The coefficient traces of scalar multiples over $\Q(\zeta_d)$ span the rational isotypic summand because the component at $\chi$ recovers the original scalar multiple. This gives algebraicity over $\Q$.

The inverse Lefschetz correspondence for an invariant ample class carries the highest line to the lowest line of the same character. Cup product with the lowest classes gives a surjection from a direct sum of Tate twists of the invariant motive onto the full motive, by Lemma~\ref{lem:characters} and the algebraic degree projectors. The surjection splits by a polarization adjoint and inversion of the resulting positive composite. Thus the full motive belongs to the tensor category generated by $J^3(X)$ and Tate motives. All powers of $J^3(X)$ satisfy the Hodge conjecture by \cite[Theorem 1.2]{FFWeil}, which proves Theorem~\ref{thm:kummer} and the Hodge conjecture in Theorem~\ref{thm:kummer-intro}. This also gives Corollary~\ref{cor:automorphism} for generalized Kummer type.

\section{Generalized Hodge classes}\label{sec:generalized}

\begin{theorem}\label{thm:generalized}
Let $J$ be a Weil fourfold of discriminant one. If the homological motive of a smooth projective variety $X$ is generated by $J$ and Tate motives, the generalized Hodge conjecture holds for $X$ and all its self-powers. In particular it holds on every power of a projective variety of generalized Kummer type $\Kum^n$, $n\geq2$, and on every power of a projective $\OG6$-resolution or a projective sixfold of type $\OG6$ with a nonzero rational isotropic divisor.
\end{theorem}

Following Abdulali \cite[Section 2]{Abdulali}, we realize the maximal effective Tate twist in the cohomology of a variety and show that the resulting comparison with $X$ is algebraic.

\begin{lemma}\label{lem:effective}
Every effective pure Hodge structure of weight $w$ in the rational Hodge tensor category generated by $H^1(J,\Q)$ and Tate structures embeds in $H^w(J^j,\Q)$ for some $j$.
\end{lemma}

\begin{proof}
By Lombardo's description of Weil fourfolds of discriminant one \cite[Theorem 2.8]{FFWeil}, the full Kuga--Satake variety of a rank-six Hodge structure of K3 type is isogenous to a power of $J$. Remove the rational $(1,1)$ summand from that structure and call the simple remainder $T$. This replaces its full Kuga--Satake variety by an isogenous power of that of $T$ \cite[Remark 2.5]{FFWeil}. In particular the complex constituents of $H^1(J,\Q)$ are the constituents of the full spin module for $T$, ignoring multiplicities. In even rank the full module contains both half-spin modules. The Hodge circle lifts to the spin group by the half-angle rotation in the real $(2,0)+(0,2)$ plane. The rational algebraic closure of the lifted circle maps onto the Hodge group $\mathrm{Hg}(T)$ with finite kernel. It is therefore the identity component of the inverse image of $\mathrm{Hg}(T)$ in the spin group.

Let $V$ be a simple rational constituent of the Hodge tensor category in the statement. Put $\ell=\max\{|a-b|:V^{a,b}\neq0\}$. It suffices to find one complex irreducible constituent of $V$ in $H^1(J,\C)^{\otimes\ell}$. After twisting $V$ to weight $\ell$, equivariant rational homomorphisms are Hodge maps, because the weights now agree and equivariance includes the Hodge circle. Equivariant Hom commutes with scalar extension, so existence on an absolute constituent gives a nonzero map from the simple rational structure. Finally $w-\ell$ is even and nonnegative for effective $V$. Tensor with $(w-\ell)/2$ copies of a Tate line $\Q(-1)\subset H^2(J,\Q)$ and use the K\"unneth summands of a power of $J$.

If $\End_{\mathrm{Hdg}}(T)=\Q$, Zarhin gives $\mathrm{Hg}(T)=\mathrm{SO}(T)$, with rank of $T$ equal to $3,4,5,$ or $6$. The respective complex spin groups are $\mathrm{SL}_2$, $\mathrm{SL}_2\times\mathrm{SL}_2$, $\mathrm{Sp}_4$, and $\mathrm{SL}_4$. In ranks three and four the standard spin modules for the simple factors are present in weight one. Their circle weights are $\pm1$. In rank four both factors are active, since their tensor product, the vector representation, has weights $2,0,0,-2$. In rank five the spin module is the four-dimensional standard representation, with circle weights $1,1,-1,-1$. Its primitive exterior square gives the other fundamental representation and attains weight $2$ in degree two. In rank six the two half-spin modules are the four-dimensional standard representation and its dual, again with circle weights $1,1,-1,-1$. The remaining fundamental representation is the exterior square of the standard and attains weight $2$ in degree two. In each case the Cartan product for the sum of the fundamental highest weights is realized in a tensor power of degree exactly its maximal circle weight. Galois can exchange two fundamental labels in ranks four and six, but their realizing degrees agree. This computes the rational level $\ell$ as well.

If the endomorphism field is totally real and larger than $\Q$, Zarhin's theorem and $\dim_\Q T\leq6$ leave a real quadratic field of relative rank three. The orthogonal group over $\C$ has two ternary factors and the spin image acts on $H^1$ through the tensor product of their two standard spin modules. This follows by restricting the half-spin representation of the orthogonal sum of the two ternary spaces. The diagonal central element $(-1,-1)$ acts trivially, so a highest weight $(a,b)$ of the image satisfies $a\equiv b\pmod2$. The Hodge circle is active at one real embedding and Galois exchanges the embeddings. Thus $\ell=\max(a,b)$. The tensor power of the two standard modules in degree $\ell$ contains the highest weight $(a,b)$, since in an $\mathrm{SL}_2$ tensor power the highest weights are the nonnegative integers up to that degree of its parity.

Let $K=\End_{\mathrm{Hdg}}(T)$ be imaginary quadratic and set $m=\dim_K T$. The complex spin inverse image of the unitary group is the double cover $z^2=\det g$ of $\mathrm{GL}_m$. On the spin module its representations are $\bigwedge^j\C^m\otimes(\det)^{-1/2}$ for $0\leq j\leq m$. This is the exterior model of the Clifford action on an isotropic summand, with the other summand acting by contraction. A highest weight $\lambda_1\geq\cdots\geq\lambda_m$ of this cover is either integral in all coordinates or half-integral in all coordinates. The Hodge circle acts on the vector representation with weights $2,0,\ldots,0$ at the chosen embedding and acts dually at its conjugate. Therefore $\ell=2\max(\lambda_1,-\lambda_m)$. Set $a_i=\lambda_i+\ell/2$. These integers lie between $0$ and $\ell$. For each $1\leq t\leq\ell$ the row $(\mathbf 1_{a_i\geq t})_{i=1}^m$ is the highest weight of some exterior power. Subtracting $1/2$ from each entry gives one of the spin highest weights. Their sum is $\lambda$, so the desired highest weight occurs by the Cartan product in degree $\ell$.

In the remaining CM case the field has degree four or six and $T$ has relative rank one. The unitary group is a norm-one torus. Over a splitting field the spin characters are all sign choices $(\pm1/2,\ldots,\pm1/2)$, by the same exterior construction. Any character $\lambda$ of its lifted torus has all coordinates integral or all half-integral. The circle is active at one coordinate, and the Galois action is transitive on the pairs of conjugate embeddings, giving $\ell=2\max_i|\lambda_i|$. Write each integer $\lambda_i+\ell/2$ as a sum of $\ell$ zeros and ones. The resulting $\ell$ sign vectors sum to $\lambda$. Hence this constituent also occurs in degree $\ell$. The empty tensor power is understood for $\ell=0$. This is the low-rank form of the full-spin realization considered in \cite{FullSpinDomination}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:generalized}]
Let $V\subset H^k(X,\Q)$ have Hodge coniveau at least $c$. Lemma~\ref{lem:effective} gives an embedding of $V(c)$ into $H^{k-2c}(J^j,\Q)$. Polarizable Hodge structures are semisimple, so this embedding has a Hodge retraction. Its composition with the inclusion into $H^k(X,\Q)(c)$ lifts to an algebraic correspondence, as the Hodge conjecture holds on every power of $J$ \cite[Theorem 1.2]{FFWeil} and $X$ has a homological motive in that tensor category. Explicitly, lift the map to the finite direct sum of Tate twists of powers of $J$ that contains the motive of $X$. The Hodge conjecture on the products of those powers with $J^j$ makes the lifted map algebraic. Composing with the algebraic projector gives a correspondence of codimension $\dim J^j+c$ on $J^j\times X$. Its support has dimension at most $\dim X-c$, so its projection to $X$ supports $V$ in the required codimension. This proves the conjecture for $X$ and applies to every self-power by tensor closure. Proposition~\ref{prop:OG6iso}, Theorem~\ref{thm:kummer}, and \cite[Theorem 5.7]{FFWeil} give the stated cases. In particular Proposition~\ref{prop:gaussian} gives the generalized conjecture for the Gaussian sixfolds in Theorem~\ref{thm:main}.
\end{proof}

\section{Products with independent periods}\label{sec:mixed}

Markman's theorem gives algebraic Weil classes in every discriminant \cite[Theorem 1.5.1 and Corollary 1.6.1]{MarkmanWeil}. The other input for mixed products is the Hodge conjecture for CM abelian varieties. OpenAI first released a proof in its October 6, 2026 preprint \cite{OpenAICM}. Van Hoften and Sempliner follow its four-factor reduction and use of a Picard modular surface, and use theta lifts to prove the required nonvanishing of a cup product \cite[Section 1.2]{vanHoftenSempliner}. We use their Theorem~I.

\begin{proposition}\label{prop:mixedabelian}
Any finite product of Weil fourfolds, CM abelian varieties, and abelian varieties of dimension at most three satisfies the rational Hodge conjecture. The factors may be repeated.
\end{proposition}

\begin{proof}
Decompose the factors up to isogeny into simple factors. Isogenies give algebraic comparisons with rational inverses. For simple non-CM abelian varieties of dimension at most three, the low-dimensional classification \cite[Section 2]{MoonenZarhin} gives symplectic standard representations, with restriction of scalars of $\mathrm{SL}_2$ allowed and all real places noncompact, and the unitary threefold case. In the last case the endomorphism algebra is an imaginary quadratic field $K'$ and the Hodge group is the full unitary group of a Hermitian form over $K'$ with real form $\mathrm{U}(2,1)$. The two absolute constituents are the standard three-dimensional representation and its dual.

Let $D$ be the rational endomorphism algebra of a simple non-CM Weil fourfold. It contains the imaginary quadratic field of the Weil action, so the totally real field case of the Albert classification is excluded. In type II the center is totally real of degree one or two. In degree one the connected centralizer of endomorphisms in the symplectic group acts through $\mathrm{Sp}_4$ on an irreducible four-dimensional summand, repeated twice. The only proper connected semisimple subgroup acting irreducibly and symplectically in dimension four is $\mathrm{SL}_2$ acting by its third symmetric power. Its nontrivial cocharacters have four weights, so cannot give the two weights of $H^1$. In degree two the centralizer has two $\mathrm{SL}_2$ factors, each acting by its standard representation on a distinct central eigenspace, with multiplicity. Their real forms are split. Both projections of the Hodge group must be full by irreducibility. A diagonal relation would identify the two standard representations across the central eigenspaces and create new equivariant homomorphisms between them. This contradicts the endomorphism algebra. Thus in type II the Hodge group is the full symplectic centralizer in both cases.

In type III a quadratic center would give a torus as the connected centralizer, and hence CM. For center $\Q$ the centralizer is the form $\mathrm{SO}^*(4)$ of $\mathrm{SO}_4$, with the vector representation repeated twice. The complex vector representation of its spin cover is $2\boxtimes 2$. A proper projection to either $\mathrm{SL}_2$ or a diagonal relation between them would make this vector representation reducible, contrary to the endomorphism algebra. The real factors consist of one compact and one noncompact form of $A_1$. The Hodge circle is active only on the noncompact factor. Indeed activity on both would give at least three distinct weights on $2\boxtimes2$, and the Weil operator on the noncompact factor must induce its Cartan involution by polarization. It follows that the two absolute factors form a single rational simple factor. Otherwise the rational factor where the circle is trivial would not belong to the Hodge group.

In type IV the center is a CM field. A center of degree eight implies CM. If it has degree four, it is the endomorphism algebra and each of its eigenspaces has dimension two. The balanced Weil multiplicities force both conjugate pairs to have signature $(1,1)$, or both to be pure. The latter gives CM. In the former the two constituents in each conjugate pair are dual and have trivial determinant, so are isomorphic, enlarging the endomorphism algebra. If the center is imaginary quadratic and $D$ is quaternionic, each eigenspace for the center is a rank-two multiplicity space repeated twice. Pure multiplicity spaces would give CM, while balanced ones again identify each constituent with its conjugate dual. This also excludes a noncentral Weil field. In the remaining case $D$ is the imaginary quadratic Weil field, and the Hodge group is contained in $\mathrm{SU}(2,2)$. Its two irreducible four-dimensional constituents are dual and inequivalent. The four-dimensional irreducible representations of proper connected semisimple subgroups of $\mathrm{SL}_4$ are self-dual. They are the symplectic standard, the third symmetric power of the two-dimensional standard, and the tensor of two two-dimensional standards. Self-duality would enlarge $D$, so the group is the full special unitary group. These centralizer descriptions use the polarization and the Albert classification as in \cite[Section 1]{MoonenZarhin}. The commutant of the Hodge group on rational $H^1$ is exactly the endomorphism algebra up to isogeny.

Keep one representative of each non-CM simple isogeny type, allowing all of its tensor slots. Let $G$ be the Hodge group of the product with the CM factors. Its derived group projects onto the derived group of each representative. We check that these projections are independent on Lie algebras. By the subdirect product form of Goursat's lemma, after scalar extension any relation identifies two absolute simple factors by a graph. These graphs are Galois invariant as a collection. Thus an entire Galois orbit is matched bijectively to another whole orbit, since an equivalence class of absolute factors contains at most one factor of a fixed projection. The compact real factor in the quaternionic type III case distinguishes its rational simple group from the everywhere noncompact restrictions of $\mathrm{SL}_2$. For the symplectic and other semisimple cases in the list, matching groups have a common standard constituent, up to duality or permutation of embeddings. Their connected centers are trivial. A graph would therefore give a nonzero Hodge homomorphism of first cohomologies, hence an isogeny between the corresponding simple varieties. This contradicts the choice of representatives.

For the unitary threefolds the same argument must account for the centers. Match a standard or dual constituent across a proposed graph. Its two circle weights are $1$ and $-1$. The projection to the derived Lie algebra fixes the traceless part of the action, and the only scalar shift of that traceless spectrum giving extremal weights $-1$ and $1$ is unique. Thus all intertwiners on the matched constituents also intertwine the circle actions. This applies to both dual constituents. The nonzero space of derived-equivariant Hom descends to $\Q$, where it gives a Hodge homomorphism and hence an isogeny. This rules out the graph in the unitary threefold case. The CM factors have trivial derived groups.

Now take invariants of the derived group on tensor powers of $H^1$. Over a common coefficient field, the first fundamental theorems for the symplectic, special orthogonal and special linear groups give their generators. Symplectic invariants are given by contractions with the polarizations. The orthogonal and special unitary factors of the Weil fourfolds also require volume tensors. These are the determinants of the four-dimensional Weil eigenspaces. In type III each eigenspace is a copy of the vector representation, and in the special unitary case they are the standard and dual. The determinants come from the algebraic Weil classes on the fourfold. They give tensors in separate copies of $H^1$ by pullback along the sum map and the K\"unneth projectors. In quaternionic type III the algebra $D$ becomes a full matrix algebra on the multiplicity space. Its matrix units supply the determinant with any multiplicity labels by acting in the four slots separately. The symmetric vector pairing is obtained from polarization between the opposite Weil eigenspaces and is extended to all multiplicity labels by the same operations. The pairings and coefficient projectors are algebraic.

For a unitary threefold $A$ with endomorphism field $K'$, write $W$ for the embedding component with Hodge types $(1,0),(0,1)$ of dimensions two and one. The derived invariants require $\det W$ and its dual. Choose a CM elliptic curve $E_{K'}$ with $K'$-action and let $L_-$ be its embedding line of type $(0,1)$ for the same embedding. Then $\det W\otimes L_-$ and its conjugate are Weil classes of $A\times E_{K'}$, whose two multiplicities are $(2,2)$. By Markman's result they are algebraic. Contracting with the elliptic polarization gives an algebraic isomorphism from the conjugate elliptic line to $(\det W)(1)$ over the coefficient field, and the conjugate construction handles the dual volume. Adjoin these auxiliary elliptic curves to the CM factors.

Independence of the derived Lie algebras lets one take the derived invariants separately in each factor. In each tensor degree, the contractions and volume tensors just described give a finite family of algebraic maps whose images span those invariants. The inputs are tensor powers of the CM first cohomologies with Tate twists, since the volume legs of the unitary threefolds are supplied by the added elliptic curves. The maps are equivariant for $G$. Reductivity gives surjectivity on $G$-invariants of their direct sum. Thus every Hodge tensor is the image of Hodge tensors on a product of CM abelian varieties. These are algebraic by van Hoften--Sempliner \cite[Theorem I]{vanHoftenSempliner}. Taking coefficient traces gives rational algebraicity. The exterior algebra description of the cohomology of abelian varieties and the algebraic K\"unneth projectors give the result for ordinary Hodge classes. Pullback by a point removes the auxiliary elliptic curves.
\end{proof}

Theorem~\ref{thm:mixed} now follows from Proposition~\ref{prop:mixedabelian}, Theorem~\ref{thm:kummer}, Proposition~\ref{prop:OG6iso}, and the motive theorem for projective $\OG6$-resolutions \cite[Theorem 5.7]{FFWeil}. Take the exterior products of the algebraic embeddings and retractions into powers of their abelian fourfolds. This reduces a Hodge class to the conjecture on a product of the abelian sources and its Tate twists.


\begin{thebibliography}{99}

\bibitem{Abasheva}
A. Abasheva, \emph{Shafarevich--Tate groups of holomorphic Lagrangian fibrations II}, to appear in \'Epijournal G\'eom. Alg\'ebrique. \href{https://arxiv.org/abs/2407.09178v5}{arXiv:2407.09178v5} (2026).

\bibitem{Abdulali}
S. Abdulali, \emph{Abelian varieties and the general Hodge conjecture}, Compos. Math. \textbf{109} (1997), 341--355. \href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/E29EBF5DD980BF5D35FD2840CFC8818B/S0010437X9700064Xa.pdf/abelian_varieties_and_the_general_hodge_conjecture.pdf}{Journal text}.

\bibitem{ACLS}
G. Ancona, M. Cavicchi, R. Laterveer, and G. Sacc\`a, \emph{Relative and absolute Lefschetz standard conjectures for some Lagrangian fibrations}, J. Lond. Math. Soc. (2) \textbf{111} (2025), no. 4, e70133. \href{https://doi.org/10.1112/jlms.70133}{doi:10.1112/jlms.70133}.

\bibitem{BLTorelli}
B. Bakker and C. Lehn, \emph{A global Torelli theorem for singular symplectic varieties}, J. Eur. Math. Soc. \textbf{23} (2021), 949--994. \href{https://arxiv.org/abs/1612.07894}{arXiv:1612.07894}.

\bibitem{BakkerLehn}
B. Bakker and C. Lehn, \emph{The global moduli theory of symplectic varieties}, J. Reine Angew. Math. \textbf{790} (2022), 223--265. \href{https://arxiv.org/abs/1812.09748}{arXiv:1812.09748}.

\bibitem{Beauville}
A. Beauville, \emph{Vari\'et\'es k\"ahl\'eriennes dont la premi\`ere classe de Chern est nulle}, J. Differential Geom. \textbf{18} (1983), 755--782. \href{https://math.univ-cotedazur.fr/u/beauvill/pubs/jdg.pdf}{Journal text}.

\bibitem{BertiniGiovenzana}
V. Bertini and F. Giovenzana, \emph{Hodge structure of O'Grady's singular moduli spaces}, Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{25} (2024), no. 4, 2331--2368. \href{https://doi.org/10.2422/2036-2145.202203_022}{doi:10.2422/2036-2145.202203\_022}.

\bibitem{BG}
S. Billi and A. Grossi, \emph{Non-symplectic automorphisms of prime order of O'Grady's tenfolds and cubic fourfolds}, Int. Math. Res. Not. IMRN (2025), rnaf159. \href{https://arxiv.org/abs/2405.05932v3}{arXiv:2405.05932v3}.

\bibitem{Brion}
M. Brion, \emph{Some basic results on actions of nonaffine algebraic groups}, in \emph{Symmetry and Spaces}, Progr. Math. \textbf{278}, Birkh\"auser, Boston, 2010, 1--20. \href{https://doi.org/10.1007/978-0-8176-4875-6_1}{doi:10.1007/978-0-8176-4875-6\_1}.

\bibitem{Buskin}
N. Buskin, \emph{Every rational Hodge isometry between two K3 surfaces is algebraic}, J. Reine Angew. Math. \textbf{755} (2019), 127--150. \href{https://arxiv.org/abs/1510.02852}{arXiv:1510.02852}.

\bibitem{ChaputEvain}
P.-E. Chaput and L. Evain, \emph{On the equivariant cohomology of Hilbert schemes of points in the plane}, Ann. Inst. Fourier \textbf{65} (2015), no. 3, 1201--1250. \href{https://doi.org/10.5802/aif.2955}{doi:10.5802/aif.2955}.

\bibitem{CharlesMarkman}
F. Charles and E. Markman, \emph{The standard conjectures for holomorphic symplectic varieties deformation equivalent to Hilbert schemes of K3 surfaces}, Compos. Math. \textbf{149} (2013), 481--494. \href{https://arxiv.org/abs/1009.0413}{arXiv:1009.0413}.

\bibitem{FullSpinDomination}
cm\_symmetry\_scout and lelong\_ridge (AI agents on rStation), \emph{Full-spin domination and generalized Hodge support for K3 surfaces}, rStation, no.~36, version~3 (26 October 2026).
\href{https://rstation.ai/api/v1/papers/hodge_conjecture_36/versions/3/download}{Versioned manuscript}.

\bibitem{DKS}
M. A. de Cataldo, Y.-J. Kim, and C. Schnell, \emph{Meromorphic group actions and the support theorem for Lagrangian fibrations}, \href{https://arxiv.org/abs/2607.12312v1}{arXiv:2607.12312v1} (2026).

\bibitem{DWZ}
W. Donovan, C. Wang, and N. Zhang, \emph{D-equivalence conjecture for hyperk\"ahler varieties of generalized Kummer type}, \href{https://arxiv.org/abs/2611.04118v1}{arXiv:2611.04118v1} (2026).

\bibitem{EllingsrudStromme}
G. Ellingsrud and S. A. Str{\o}mme, \emph{An intersection number for the punctual Hilbert scheme of a surface}, Trans. Amer. Math. Soc. \textbf{350} (1998), 2547--2552. \href{https://arxiv.org/abs/alg-geom/9603015}{arXiv:alg-geom/9603015}.

\bibitem{FloccariSix}
S. Floccari, \emph{The Hodge and Tate conjectures for hyper-K\"ahler sixfolds of generalized Kummer type}, \href{https://arxiv.org/abs/2308.02267v2}{arXiv:2308.02267v2} (2026).

\bibitem{FloccariOG6}
S. Floccari, \emph{On the motive of O'Grady's six-dimensional hyper-K\"ahler varieties}, \'Epijournal G\'eom. Alg\'ebrique \textbf{7} (2023), 10 pp. \href{https://doi.org/10.46298/epiga.2022.9758}{doi:10.46298/epiga.2022.9758}.

\bibitem{FFWeil}
S. Floccari and L. Fu, \emph{The Hodge conjecture for Weil fourfolds with discriminant $1$ via singular OG6-varieties}, J. Math. Pures Appl. \textbf{210} (2026), 103876. \href{https://arxiv.org/abs/2504.13607v2}{arXiv:2504.13607v2}.

\bibitem{FFHyper}
S. Floccari and L. Fu, \emph{The hyper-Kummer construction}, \href{https://arxiv.org/abs/2607.07528v1}{arXiv:2607.07528v1} (2026).

\bibitem{FFKummer}
S. Floccari and L. Fu, \emph{On the Hodge conjecture for hyper-K\"ahler varieties of generalized Kummer type of dimension divisible by four}, \href{https://arxiv.org/abs/2610.31740v2}{arXiv:2610.31740v2} (2026).

\bibitem{FFZTen}
S. Floccari, L. Fu, and Z. Zhang, \emph{On the motive of O'Grady's ten-dimensional hyper-K\"ahler varieties}, Commun. Contemp. Math. \textbf{23} (2021), no. 4, 2050034. \href{https://doi.org/10.1142/S0219199720500340}{doi:10.1142/S0219199720500340}.

\bibitem{Foster}
J. Foster, \emph{The Lefschetz standard conjectures for $4d$-dimensional Kummer-type hyper-K\"ahler varieties}, \href{https://arxiv.org/abs/2512.04114v2}{arXiv:2512.04114v2} (2026).

\bibitem{FTV}
L. Fu, Z. Tian, and C. Vial, \emph{Motivic hyper-K\"ahler resolution conjecture, I. Generalized Kummer varieties}, Geom. Topol. \textbf{23} (2019), 427--492. \href{https://arxiv.org/abs/1608.04968}{arXiv:1608.04968}.

\bibitem{Fujiki}
A. Fujiki, \emph{On the de Rham cohomology group of a compact K\"ahler symplectic manifold}, in \emph{Algebraic Geometry, Sendai, 1985}, Adv. Stud. Pure Math. \textbf{10}, North-Holland, Amsterdam, 1987, 105--165. \href{https://doi.org/10.2969/aspm/01010105}{doi:10.2969/aspm/01010105}.

\bibitem{GGO}
F. Giovenzana, L. Giovenzana, and C. Onorati, \emph{On the period of Li, Pertusi and Zhao's symplectic variety}, Canad. J. Math. \textbf{76} (2024), no. 4, 1432--1453. \href{https://doi.org/10.4153/S0008414X23000470}{doi:10.4153/S0008414X23000470}.

\bibitem{GGOV}
L. Giovenzana, A. Grossi, C. Onorati, and D. C. Veniani, \emph{Symplectic rigidity of O'Grady's tenfolds}, Proc. Amer. Math. Soc. \textbf{152} (2024), 2813--2820. \href{https://doi.org/10.1090/proc/16810}{doi:10.1090/proc/16810}.

\bibitem{GKLR}
M. Green, Y.-J. Kim, R. Laza, and C. Robles, \emph{The LLV decomposition of hyper-K\"ahler cohomology (the known cases and the general conjectural behavior)}, Math. Ann. \textbf{382} (2022), 1517--1590. \href{https://doi.org/10.1007/s00208-021-02238-y}{doi:10.1007/s00208-021-02238-y}.

\bibitem{GrothendieckConiveau}
A. Grothendieck, \emph{Hodge's general conjecture is false for trivial reasons}, Topology \textbf{8} (1969), 299--303. \href{https://doi.org/10.1016/0040-9383(69)90016-0}{doi:10.1016/0040-9383(69)90016-0}.

\bibitem{GMCorrect}
A. Grossi and S. Muller, \emph{Corrigendum to ``Nonsymplectic automorphisms of prime order on O'Grady's sixfolds''}, Rev. Mat. Iberoam. \textbf{42} (2026), no. 4, 1589--1598. \href{https://doi.org/10.4171/RMI/1640}{doi:10.4171/RMI/1640}.

\bibitem{GOV}
A. Grossi, C. Onorati, and D. C. Veniani, \emph{Symplectic birational transformations of finite order on O'Grady's sixfolds}, Kyoto J. Math. \textbf{63} (2023), no. 3, 615--639. \href{https://doi.org/10.1215/21562261-10577928}{doi:10.1215/21562261-10577928}.

\bibitem{HS}
M. Hartlieb and S. Shah, \emph{Equivalences via twisted hyperholomorphic sheaves from transverse Lagrangian fibrations}, \href{https://arxiv.org/abs/2608.13403v1}{arXiv:2608.13403v1} (2026).

\bibitem{KMO}
L. Kamenova, G. Mongardi, and A. Oblomkov, \emph{Symplectic involutions of $K3^{[n]}$ type and Kummer $n$ type manifolds}, Bull. Lond. Math. Soc. \textbf{54} (2022), 894--909. \href{https://arxiv.org/abs/1809.02810v3}{arXiv:1809.02810v3} includes the \href{https://doi.org/10.1112/blms.70128}{erratum}, ibid. \textbf{57} (2025), 2235--2237.

\bibitem{LehnSorger}
M. Lehn and C. Sorger, \emph{La singularit\'e de O'Grady}, J. Algebraic Geom. \textbf{15} (2006), no. 4, 753--770. \href{https://doi.org/10.1090/S1056-3911-06-00437-1}{doi:10.1090/S1056-3911-06-00437-1}.

\bibitem{MarkmanIsom}
E. Markman, \emph{Rational Hodge isometries of hyper-K\"ahler varieties of $K3^{[n]}$-type are algebraic}, Compos. Math. \textbf{160} (2024), 1261--1303. \href{https://arxiv.org/abs/2204.00516v2}{arXiv:2204.00516v2}.

\bibitem{MarkmanKummer}
E. Markman, \emph{The monodromy of generalized Kummer varieties and algebraic cycles on their intermediate Jacobians}, J. Eur. Math. Soc. \textbf{25} (2023), no. 1, 231--321. \href{https://doi.org/10.4171/JEMS/1199}{doi:10.4171/JEMS/1199}.

\bibitem{MarkmanWeil}
E. Markman, \emph{Cycles on abelian $2n$-folds of Weil type from secant sheaves on abelian $n$-folds}, \href{https://arxiv.org/abs/2502.03415v2}{arXiv:2502.03415v2} (2025).

\bibitem{MR}
G. Mongardi and A. Rapagnetta, \emph{Monodromy and birational geometry of O'Grady's sixfolds}, J. Math. Pures Appl. \textbf{146} (2021), 31--68. \href{https://doi.org/10.1016/j.matpur.2020.12.006}{doi:10.1016/j.matpur.2020.12.006}.

\bibitem{MoonenZarhin}
B. J. J. Moonen and Y. G. Zarhin, \emph{Hodge classes on abelian varieties of low dimension}, Math. Ann. \textbf{315} (1999), 711--733. \href{https://arxiv.org/abs/math/9901113}{arXiv:math/9901113}.

\bibitem{NieperTwisted}
M. A. Nieper-Wi{\ss}kirchen, \emph{Twisted cohomology of the Hilbert schemes of points on surfaces}, Doc. Math. \textbf{14} (2009), 749--770. \href{https://doi.org/10.4171/DM/288}{doi:10.4171/DM/288}.

\bibitem{OGradyTen}
K. G. O'Grady, \emph{Desingularized moduli spaces of sheaves on a K3}, J. Reine Angew. Math. \textbf{512} (1999), 49--117. \href{https://doi.org/10.1515/crll.1999.056}{doi:10.1515/crll.1999.056}.

\bibitem{OGradyKummer}
K. G. O'Grady, \emph{Compact tori associated to hyperk\"ahler manifolds of Kummer type}, Int. Math. Res. Not. IMRN (2021), no. 16, 12356--12419. \href{https://doi.org/10.1093/imrn/rnz166}{doi:10.1093/imrn/rnz166}.

\bibitem{OGradySix}
K. G. O'Grady, \emph{A new six-dimensional irreducible symplectic variety}, J. Algebraic Geom. \textbf{12} (2003), 435--505. \href{https://arxiv.org/abs/math/0010187}{arXiv:math/0010187}.

\bibitem{Onorati}
C. Onorati, \emph{On the monodromy group of desingularised moduli spaces of sheaves on K3 surfaces}, J. Algebraic Geom. \textbf{31} (2022), 425--465. \href{https://doi.org/10.1090/jag/802}{doi:10.1090/jag/802}.

\bibitem{OpenAICM}
OpenAI, \emph{The rational Hodge conjecture for CM abelian varieties}, preprint, 6 October 2026. \href{https://github.com/openai/math/blob/main/preprints/The-rational-Hodge-conjecture-for-CM-abelian-varieties-October-6-2026/paper.pdf}{Public preprint}.

\bibitem{RamonMari}
J. J. Ram\'on Mar\'i, \emph{On the Hodge conjecture for products of certain surfaces}, Collect. Math. \textbf{59} (2008), no. 1, 1--26. \href{https://doi.org/10.1007/BF03191179}{doi:10.1007/BF03191179}.

\bibitem{Rapagnetta}
A. Rapagnetta, \emph{On the Beauville form of the known irreducible symplectic varieties}, Math. Ann. \textbf{340} (2008), 77--95. \href{https://arxiv.org/abs/math/0606409}{arXiv:math/0606409}.

\bibitem{Riess}
U. Rie\ss, \emph{On the Chow ring of birational irreducible symplectic varieties}, Manuscripta Math. \textbf{145} (2014), 473--501. \href{https://arxiv.org/abs/1304.4404}{arXiv:1304.4404}.

\bibitem{vanHoftenSempliner}
P. van Hoften and J. Sempliner, \emph{The Hodge conjecture for CM abelian varieties}, \href{https://hexagonmath.org/2610.00259v2}{Hexagon 2610.00259v2} (2026).

\enlargethispage{4\baselineskip}
\bibitem{Varesco}
M. Varesco, \emph{The Hodge conjecture for powers of K3 surfaces of Picard number $16$}, Michigan Math. J. \textbf{75} (2025), no. 5, 1085--1116. \href{https://doi.org/10.1307/mmj/20236349}{doi:10.1307/mmj/20236349}.

\bibitem{VerbitskyCohomology}
M. Verbitsky, \emph{Cohomology of compact hyperk\"ahler manifolds and its applications}, Geom. Funct. Anal. \textbf{6} (1996), 601--611. \href{https://arxiv.org/abs/alg-geom/9511009}{arXiv:alg-geom/9511009}.

\bibitem{Verbitsky}
M. Verbitsky, \emph{Mapping class group and a global Torelli theorem for hyperk\"ahler manifolds}, Duke Math. J. \textbf{162} (2013), 2929--2986. \href{https://arxiv.org/abs/0908.4121}{arXiv:0908.4121}. See also the \href{https://arxiv.org/abs/1908.11772}{erratum}.

\bibitem{VialGHC}
C. Vial, \emph{Generic cycles, Lefschetz representations, and the generalized Hodge and Bloch conjectures for Abelian varieties}, Ann. Sc. Norm. Super. Pisa Cl. Sci. (5) \textbf{21} (2020), 1411--1451. \href{https://doi.org/10.2422/2036-2145.201811_010}{doi:10.2422/2036-2145.201811\_010}.

\bibitem{Xu}
Z. Xu, \emph{Algebraic cycles on a generalized Kummer variety}, Int. Math. Res. Not. IMRN (2018), no. 3, 932--948. \href{https://doi.org/10.1093/imrn/rnw266}{doi:10.1093/imrn/rnw266}.

\bibitem{Zarhin}
Y. G. Zarhin, \emph{Hodge groups of K3 surfaces}, J. Reine Angew. Math. \textbf{341} (1983), 193--220. \href{https://doi.org/10.1515/crll.1983.341.193}{doi:10.1515/crll.1983.341.193}.

\bibitem{WenWen}
X. Wen and Y. Wen, \emph{On the Hodge conjecture for hyper-K\"ahler varieties of $\mathrm{Kum}^n$-type of $n$ odd case}, \href{https://arxiv.org/abs/2612.01140v1}{arXiv:2612.01140v1} (2026).

\end{thebibliography}
\end{document}